\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\title{Almost-Disjoint Methods Across Mathematics:\\ A Survey of Applications and Independent Results}
\author{Haoxuan Ye}
\date{4 January 2027}
\begin{document}
\maketitle
\begin{abstract}
An almost-disjoint (AD) family is a collection of infinite subsets of the natural numbers such that any two distinct members have finite intersection. Such a family may have continuum many members. This survey examines how that combinatorial device transfers to problems in functional analysis, operator algebras, dynamical systems, and group theory, alongside results obtained by independent methods. A retrospective review of 141 public manuscript entries classifies 26 as direct AD-related techniques or constructions, 16 as AD-inspired mechanisms or specific analogues, 7 as foundational or adjacent AD work, 17 as unresolved in method attribution, and 75 as independent research with no established AD input. These figures count manuscripts, not solved open problems or cross-disciplinary applications. Worked examples illustrate how finite-overlap control interacts with analytic estimates. An appendix provides source-linked statements, scope notes, and review status for all 141 entries, identifying partial advances and previously known theorems. The manuscripts have been independently checked by AI, not externally peer-reviewed.
\end{abstract}
\tableofcontents
\section{Introduction and scope}
Almost-disjointness is a combinatorial notion of separation modulo finite sets. An almost-disjoint (AD) family on a countably infinite set is a collection of infinite subsets such that any two distinct members have finite intersection. It is maximal almost-disjoint (MAD) if it is maximal under inclusion, equivalently, if every infinite subset of the ground set meets at least one member of the family infinitely. While maximality is central to classical MAD theory, applications outside set theory often need only pairwise finite overlap, finite intersection bounds, the ideal generated by an AD family, or a dual meeting condition. Keeping these mechanisms distinct clarifies what actually drives a proof.

A standard example uses the binary tree $2^{<\omega}$. Each branch $x\in2^\omega$ determines an infinite set of initial segments, and any two distinct branches share only finitely many prefixes. Any finite collection of distinct branches therefore separates above some level. The resulting family has cardinality $\mathfrak c$ and consists of subsets of the countable set $2^{<\omega}$. Their equivalence classes form an antichain in the Boolean algebra of subsets modulo finite sets. Several operator-algebra and dynamical constructions below exploit this branch separation directly; other applications rely on ideal comparison or on finding a single set that meets a prescribed family. Routine uses of disjoint finite blocks, standard forcing, or arguments using finite sets do not by themselves make a proof an application of AD or MAD theory.

This survey draws on the public repository \href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory}{Applications of MAD Theory} and its companion \href{https://github.com/EgoFakeFantasy/InfinitaryCombinatorics}{Infinitary Combinatorics}, archived as of 4 January 2027. To keep links stable regardless of later repository edits, citations point to two fixed commits: \href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/tree/b61e1f85d268aafdfe002603a99407d58afc538f}{the main snapshot} and \href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/tree/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774}{the separate independent-research snapshot}.

\subsection{Classification and evidentiary standards}
Our review separates two questions: what method a proof actually uses, and how the proved theorem compares to the literature. Across the 141 reviewed manuscript entries, the methodological breakdown is as follows:
\begin{center}
\begin{tabular}{lr}
\hline
Provenance class & Manuscript entries\\
\hline
Substantive AD-related tools or constructions & 26\\
Specific AD-inspired mechanisms or explicit analogues & 16\\
Foundational or immediately neighboring AD work & 7\\
Method attribution unresolved & 17\\
Independent research with no established AD contribution & 75\\
\hline
Total & 141\\
\hline
\end{tabular}
\end{center}
The 26 direct-method manuscripts contain an identifiable AD construction or related combinatorial tool. The 16 manuscripts classified as AD-inspired use a specific method or structural analogue, rather than directly invoking a MAD theorem. Another 7 treat AD theory itself or closely related questions, not cross-disciplinary applications. These three categories should not be combined into a count of cross-disciplinary applications. The remaining 92 manuscripts are not counted as confirmed AD applications: 75 are catalogued separately because no clear AD contribution was established, while 17 have unresolved method attribution. These categories describe the evidence in the reviewed proofs and available research records, not unrecorded historical inspiration.

For manuscripts linked to published problems, we compare the exact question with what is proved and distinguish full answers from special cases, equivalences, consistency bounds, and alternative proofs of known theorems. Checking an argument does not establish historical priority. The appendix retains partial working notes alongside completed proofs as a research record.

\section{Applications of almost-disjointness outside set theory}

The examples in this section illustrate direct uses of AD combinatorics outside set theory. Write $\mathfrak c=2^{\aleph_0}$ and, when the ground set is $\omega$, write $\mathcal A\subseteq[\omega]^\omega$ for an almost-disjoint family. The constructions do not require maximality. Each example combines finite-intersection bounds with an additional analytic or algebraic argument specific to its setting.

\subsection{A fixed hereditary algebra with sequentially rigid multipliers}

In Theorem 1 of \emph{Derivations of simple $C^*$-algebras, III}, Tohoku Math. J. 23 (1971), 559--564, S.~Sakai constructed a simple nonunital hereditary $C^*$-algebra with scalar corona. Problems 5--7 on p.~563 ask which unital algebras arise as coronas of simple algebras; see also Question 4.21 of Farah--Ghasemi--Vaccaro--Vignati, \href{https://arxiv.org/pdf/2201.11618}{\emph{Corona rigidity}}. The theorem below supplies a single hereditary factor for all separable exact unital algebras in this realization, rather than settling the unrestricted problem.

\begin{theorem}[Manuscript 7, ZFC]
There exists a simple nonunital $C^*$-algebra $H$ with multiplier algebra $M(H)=\widetilde H$, with the following properties. For every unital $C^*$-algebra $B$, every strictly convergent sequence in $M(H\otimes_{\min} B)$ converges in norm to its strict limit. In particular, for every separable unital exact $C^*$-algebra $B$,
\[
 M(H\otimes_{\min}B)=\widetilde H\otimes_{\min} B,\qquad
 Q(H\otimes_{\min}B)\cong B.
\]
The quotient map admits the unital $*$-homomorphic section $b\mapsto 1\otimes b$. If $B$ is also simple, then $H\otimes_{\min}B$ is simple.
\end{theorem}
The convergence assertion concerns sequences, not arbitrary nets. A sequence $(T_n)$ in the multiplier algebra of $A=H\otimes_{\min} B$ converges strictly to $T$ if $\|(T_n-T)a\|\to0$ and $\|a(T_n-T)\|\to0$ for every $a\in A$.

\paragraph{Proof of the key sequential rigidity statement.}
Use Sakai's construction: take a diffuse type $\mathrm{II}_1$ factor $N$
as a $C^*$-algebra, a pure state $\varphi$, and its irreducible GNS
representation $(\pi,\xi)$.  The hereditary algebra
\[
 H=\{a\in N:\pi(a)\xi=\pi(a^*)\xi=0\}
\]
has support $1$ in the normal representation of $N$, has projection
approximate units, and has multiplier algebra $H+\mathbb C1$.
These facts are elementary consequences of maximality of the
associated left ideal and Kadison transitivity; details are in the
linked manuscript.

Let $(T_n)$ be strictly null in $M(H\otimes_{\min} B)$.
If its norms do not converge to zero, fix $\delta>0$ with
$\|T_n\|\ge\delta$ infinitely often.  Strict convergence and the
projection approximate units of the hereditary corners recursively
give indices $n_i$ and mutually orthogonal nonzero projections
$p_i\in H$ with
\[
 \|T_{n_i}(p_i\otimes1)\|>\delta/2.
\]
Indeed, having chosen $p_0,\ldots,p_{i-1}$, put $p=\sum_{j<i}p_j$.
For a sufficiently late eligible $n_i$ the norm on $p\otimes1$ is
less than $\delta/4$, and the norm on $(1-p)\otimes1$ is at least
$3\delta/4$.  A projection approximate unit of $(1-p)H(1-p)$
converges strongly to $1-p$ in the faithful normal representation,
so one of its elements is the required $p_i$.

Take an AD family $\mathcal F$ of cardinality $\mathfrak c$, for example
the branches of the binary tree, and, for $A\in\mathcal F$, set
$p_A=\sum_{i\in A}p_i$, with strong convergence in the von Neumann algebra $N$. The sums are formed in $N$, not in the possibly nonnormal GNS representation. For distinct $A,B\in\mathcal F$,
$p_Ap_B=\sum_{i\in A\cap B}p_i\in H$.  Therefore
\[
 \langle\pi(p_A)\xi,\pi(p_B)\xi\rangle=0.
\]
Normalize the nonzero vectors to obtain an orthonormal family. By Bessel's inequality only countably many of the original vectors have nonzero inner product with $\xi$.  Since
$\langle\pi(p_A)\xi,\xi\rangle=\|\pi(p_A)\xi\|^2$, choose an infinite
$A\in\mathcal F$ such that $p_A\in H$.  But for all $i\in A$,
\[
 \|T_{n_i}(p_A\otimes1)\|
 \ge \|T_{n_i}(p_i\otimes1)\|>\delta/2,
\]
contradicting strict convergence on that element. Finite pairwise intersections force $p_Ap_B\in H$ and hence make the vectors $\pi(p_A)\xi$ mutually orthogonal. Uncountability then guarantees, by Bessel's inequality, that one infinite sum $p_A$ belongs to $H$ while retaining infinitely many norm witnesses.

For nuclear separable $B$, take a sequence of finite-rank c.p.c.
maps $\theta_n$ approximating the identity.  The finite-rank slice
maps of a multiplier $T$ yield
$T_n\in M(H)\otimes_{\min} B$, uniformly bounded and strictly
convergent to $T$.  The result just proved upgrades this to norm
convergence.  For exact separable $B$, embed it unitally in
$\mathcal O_2$, apply the nuclear identity there, and use slice maps
and the common approximate unit of $H\otimes B$ and
$H\otimes\mathcal O_2$ to descend to $\widetilde H\otimes B$.
The character of $\widetilde H$ then identifies the quotient with
$B$.  This last argument uses Kirchberg's embedding theorem, not
AD combinatorics.  The manuscript proves the slice identities and
the descent explicitly.

\emph{Scope and priority.} The original broader Sakai problem is not
claimed solved here.  In particular, an anonymous December 2026
\href{https://aixiv.online/pdf/2612.02317}{AIXIV preprint}
claims the unrestricted realization; we have not verified that
proof.  Our theorem is the fixed-factor and strict-sequence
strengthening.  It is different from the separate same-corona AF
counterexample \href{https://hexagonmath.org/2701.01959v1}{hexagon:2701.01959v1},
which is based on trace scales rather than AD and is not included in
the AD application classification.
\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/sakai-fixed-hereditary-tensor-coronas-ad-sequential-rigidity.md}{Full proof, manuscript 7}.

\subsection{Continuous-function algebras as operator quotients}

Question 46(ii) of P.~Koszmider and N.~J.~Laustsen,
\emph{A Banach space induced by an almost disjoint family, admitting
only few operators and decompositions}, Adv. Math. 381 (2021),
107613, explicitly singles out all commutative separable unital
$C^*$-algebras in a wider operator-quotient realization problem.
The exact question and its subcases appear on pp.~27--28 of
\href{https://arxiv.org/pdf/2003.03832}{arXiv:2003.03832}.
Let
\[
 X_{\mathcal A}=\overline{\operatorname{span}}
       \big(c_0(\omega)\cup\{1_A:A\in\mathcal A\}\big)
       \subset\ell_\infty(\omega)
\]
and denote by $\mathscr S(X)$ the ideal of operators with separable
range.  The trace map $X_{\mathcal A}\to c_0(\mathcal A)$ takes
$x$ to $(\lim_A x)_{A\in\mathcal A}$, with kernel $c_0(\omega)$.

\begin{theorem}[Manuscript 26, ZFC]
For every nonempty compact metrizable space $K$ there is an AD family
$\mathcal A$ of cardinality $\mathfrak c$ such that
\[
 \mathscr B(X_{\mathcal A})/\mathscr S(X_{\mathcal A})\cong C(K)
\]
isometrically as unital Banach algebras, with a unital isometric
algebra section. The construction does not require $\mathcal A$ to be maximal.
\end{theorem}
This answers case (ii) of Question 46, not the full classification.

Here the AD construction is not merely a convenient way of obtaining
a Banach space.  The trace map and the finite intersections of newly added members of $\mathcal A$ impose restrictions on the matrices of bounded operators on $X_{\mathcal A}$. The following summarizes the argument.

\paragraph{Matrix lemmas and construction.}
For $T\in\mathscr B(X_{\mathcal A})$ put
$m_{pq}=(Te_q)(p)$.  Each row of $M=(m_{pq})$ is absolutely summable,
with $\sup_p\sum_q|m_{pq}|\le\|T\|$.  For all but countably many
$A\in\mathcal A$, $T1_A=M1_A$: for each $p$ subtract the absolutely
summable extension of the restriction of the functional
$x\mapsto(Tx)(p)$ to $c_0$; the difference factors through
$c_0(\mathcal A)$, so it is nonzero on only countably many generators.
Take the union of these exceptional sets over $p$.

Call $M$ accepted on $(r,b)$ if
\[
 \inf_{F\in[\omega]^{<\omega}}\sup_{p\in r}
       \sum_{q\in b\setminus F}|m_{pq}|=0.
\]
The local rejection lemma states that if no scalar $\lambda$ makes
$M-\lambda I$ accepted on $(H,H)$ for a fixed infinite $H$, then
some infinite $D\subseteq H$ has $M1_D$ divergent along $D$.
To see this, argue contrapositively.  If every $M1_D$ converges on
$D$, the difference of the two limits of $M1_b$ on an infinite
coinfinite $b$ and on $H\setminus b$ is a common scalar $\lambda$.
Indeed, split into three infinite pieces and compare the sums on
their three traces; passing to arbitrary infinite subpieces shows
that every infinite coinfinite $b$ has the same difference.  Thus
$(M-\lambda I)1_b$ converges on $H$ for every $b\subseteq H$.
Uniform approximation by finite-valued functions implies the
restricted rows are weakly Cauchy in $\ell_1(H)$.  The Schur property
makes them norm Cauchy, and hence their tails are uniformly small.

A second key lemma says that an analytic off-diagonal relation on a
Polish space either has a countable vertex cover or contains
$\mathfrak c$ edges with pairwise disjoint vertex sets.  To prove it,
work in one product of disjoint open sets not having a countable
vertex cover, represent the analytic relation as an image of a
Polish space, and delete the countably many basic-open pieces with
countable covers.  In each remaining nonempty relatively open piece
one can select two edges with disjoint endpoints.  Continuous binary
fusion with diameters tending to zero and both coordinate images
separated constructs the required matching.

Set $L=K\times2^\omega$, let $\eta:\omega\to L$ be a map
whose inverse image of every nonempty open set is infinite, and
let $\pi:L\to K$ be the first-coordinate projection. Write $\mathcal C_h$ for the collection of infinite
subsets of $\omega$ along which $\eta$ converges to $h\in L$. Sets belonging to different such collections are almost disjoint. In a recursion of length $\mathfrak c$, add members of $\mathcal A$ that, up to a finite set, are unions of one or two such convergent sets. The corresponding limit points in $L$ are not reused for other members, and in the two-set case they have the same image under $\pi$. For each $x\in K$, the construction includes $\mathfrak c$ members of $\mathcal A$ each converging to a single point in $\pi^{-1}(x)$.
Enumerate every bounded-row matrix and repeat each of the following
tasks $\mathfrak c$ times:
\begin{enumerate}
\item if a column fails to converge to zero along sets with uncountably many different limit points, add a set witnessing this failure;
\item if same-fiber scalar acceptance fails on an analytic relation
      without a countable vertex cover, choose an edge whose endpoints have not been used and apply the local rejection lemma to add a set on which the matrix image diverges;
\item if cross-label acceptance fails without a countable vertex
      cover, choose unused source and target limit points, find a source
      set whose matrix image is bounded away from zero on an
      infinite target set, and add members of $\mathcal A$ on which that image fails to converge or whose nonzero limits violate the $c_0(\mathcal A)$ condition.
\end{enumerate}
For the last step, choose successive disjoint finite column sets
and rows with mass bounded below, choose one complex quadrant
to preserve a nontrivial sum, and make the earlier and later
contributions on each chosen row small.  If a set with an unused limit point in the target fiber has matrix image converging to zero, combine it with the set on which the image is bounded away from zero. Otherwise, use a set on which the image diverges or infinitely many members with distinct unused limit points and nonzero trace values bounded away from zero. Sets associated with distinct limit points have finite intersection. At stage $\alpha<\mathfrak c$, fewer than $\mathfrak c$ limit points have been used. Thus an edge with both endpoints unused can be chosen from a matching of size $\mathfrak c$, even when $\mathfrak c$ is singular.

For any bounded operator on $X_{\mathcal A}$, the three construction requirements, together with the matrix identity and the $c_0(\mathcal A)$ trace condition, show that all but countably many limit points in $L$ satisfy the required acceptance and column-convergence properties. For every remaining $h$, a scalar $a(\pi h)$ makes the matrix accepted on sets converging to $h$, and the matrix is also accepted on pairs of sets converging to distinct remaining points. For every fixed column, the entries tend to zero along these sets. The scalar is the same for remaining points in a given fiber. To prove continuity, suppose $x_j\to x$ in $K$ and choose a second coordinate $z\in2^\omega$ outside the second-coordinate projections of all exceptional points, so $(x_j,z)$ and $(x,z)$ are nonexceptional.  Choose successive points near $(x_j,z)$ whose diagonal
entries approximate $a(x_j)$.  They converge to $(x,z)$, forcing
$a(x_j)\to a(x)$.

The pointwise multiplier
$\rho(a)x(p)=a(\pi\eta(p))x(p)$ preserves $X_{\mathcal A}$ and
is isometric.  The acceptance and fixed-column convergence imply that, for all but countably many members $A\in\mathcal A$, the trace of $(T-\rho(a))1_A$ vanishes on all members associated only with nonexceptional limit points. The trace of its range is therefore supported on a countable subfamily, including the contributions from $c_0$ and the exceptional generators. Hence $T-\rho(a)$ has separable range. The continuum many members converging to single points in each fiber imply that $\rho(a)$ has nonseparable range whenever $a\ne0$.  Thus the quotient is exactly $C(K)$; the
diagonal estimate makes the coefficient map contractive and
$\rho$ is its isometric section.

The analytic matching argument and the matrix acceptance criterion adapt the Koszmider--Laustsen AD quotient method; compare their scalar and matrix realizations and A.~Acuaviva, \href{https://arxiv.org/html/2511.22339v2}{arXiv:2511.22339v2} (2026), Theorem 1.5, concerning specified products of matrix, incidence, and $B(c_0)$ algebras. The literature searches did not identify an earlier general $C(K)$ realization in the same separable-range quotient setting; priority remains provisional.
\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/koszmider-laustsen-q46-ii.md}{Full proof, manuscript 26}.

\subsection{Covering numbers in arbitrary infinite groups}

I.~V.~Protasov, \emph{Packings and coverings of groups: some results
and open problems}, Mat. Stud. 33 (2010), 115--119,
\href{https://matstud.org.ua/texts/2010/33_2/115-119.pdf}{Problem 3,
p.~117}, asks whether the covering spectrum of every infinite
group $G$ consists of all nonzero cardinals at most $|G|$.
For nonempty $A\subseteq G$, write
$\operatorname{cov}(A)=\min\{|F|:F\subseteq G,\ FA=G\}$.

\begin{theorem}[Manuscript 28, ZFC]
For every infinite group $G$ and every infinite cardinal $\kappa\le |G|$, there exist a subgroup $H\le G$ of cardinality $\kappa$ and a subset $A\subseteq G$ meeting each right coset $Hg$ in exactly one point, such that $\operatorname{cov}(A)=\kappa$. Consequently, together with the known finite cases, the covering spectrum of $G$ is the set of all nonzero cardinals at most $|G|$.
\end{theorem}

For regular $\kappa$, the proof extends the countable-ground-set notion of almost-disjointness to a family of infinite subsets of the possibly uncountable group $G$, still requiring finite intersections of distinct members. The particular AD construction is a set $Y\subseteq H$ of size $\kappa$
whose distinct left translates meet in at most two points.
Choose $y_\alpha$ recursively, excluding all $x$ for which
$x a^{-1}$ or $a x^{-1}$ equals an already realized nonidentity
difference $bc^{-1}$ of old elements.  At each stage fewer than
$\kappa$ values are forbidden.  A nonidentity difference is first
realized at a single stage and at most twice there, so all
distinct translates are almost disjoint with bound two.
For regular $\kappa$ no coset of a subgroup of size $\kappa$
is covered by fewer than $\kappa$ such translates: if one translate
has a large intersection, move it within the coset to an unused
translate and invoke the bound two; otherwise use regularity.
A transversal chosen over each double coset $HxH$ can therefore
avoid all earlier registered translates of $Y$ in every large
left-right intersection cell.  Small cells are handled by
matching distinct left and right cosets.  For regular $\kappa$, the resulting $A$ satisfies
$|gA\cap Y|<\kappa$ for each $g$, so regularity implies that fewer than $\kappa$
translates cannot cover $Y$.  For uncountable limit $\kappa$, including singular cardinals, the full proof instead uses a subgroup-avoidance recursion which bounds
$|gA\cap H_{\nu^+}|\le\nu$ for every infinite $\nu^+<\kappa$,
which excludes the same covers without a regularity assumption.

Protasov obtained earlier results under restrictive cardinal-arithmetic hypotheses (Theorem 3) and for abelian groups (Theorem 4). The regular-cardinal argument uses translates with intersections bounded by two. The separate limit-cardinal argument is needed to cover all infinite groups. We make no claim concerning the packing spectrum; targeted searches, including the Hexagon index, did not identify a prior general proof.
\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/algebra/group-theory/protasov-covering-spectrum.md}{Full proof, manuscript 28}.

\subsection{A finite-power threshold for complemented copies of \texorpdfstring{$c_0$}{c0}}

L.~Candido and P.~Koszmider, \emph{On complemented copies of
$c_0(\omega_1)$ in $C(K^n)$ spaces}, Studia Math. 233 (2016),
209--226, \href{https://www.impan.pl/shop/en/publication/transaction/download/product/91587#page=6}{p.~214},
ask whether a continuum-weight example exhibiting a transition
between finite powers can be constructed in ZFC without the weakly
Lindelöf requirement.

\begin{theorem}[Manuscript 41, ZFC]
For each integer $d\ge1$ there is a scattered compact space
$K$ of weight $\mathfrak c$ such that $C(K^m)$ is half-pcc for
$1\le m\le d$, and $C(K^m)$ contains a complemented isometric
copy of $c_0(\mathfrak c)$ for $m>d$.
\end{theorem}

The construction uses $d+1$ scattered locally compact pieces
$L_i$ with common isolated labels $t\in B_*$, each with two tagged
points $p^i_{t,0},p^i_{t,1}$.  A simultaneous Bernstein partition
of the real line permits independently prescribed label colors
on every perfect matching of finite tuples.  New accumulation
points are assigned labels used on at most $d$ sides, and each
is supported by a tail of disjoint compact pieces of lower rank.
This realizes small-product diversity while preserving the essential
higher-order AD condition: if $C_i$ is a compact subset of $L_i$,
then
\[
 \bigcap_{i=0}^d \{t:p^i_{t,0}\in C_i\text{ or }p^i_{t,1}\in C_i\}
 \text{ is finite}.
\]
Indeed, reduce each compact to finitely many basic compact
neighborhoods, and induct on the sum of their finite ranks.
A rank-zero trace has at most one label.  Otherwise two center labels
have different indices, so their sufficiently late child pieces
have disjoint index ranges.  One may reduce to finitely many
earlier pieces on one of these two sides, decreasing rank.

Put $K_i=L_i\cup\{\infty_i\}$ and $K=\bigsqcup_iK_i$.
The small-side diversity proof gives half-pcc for powers
$m\le d$ by the cited Candido--Koszmider criterion.  In the product
of all $d+1$ pieces consider
$\mu_t=\bigotimes_i(\delta_{p^i_{t,0}}-\delta_{p^i_{t,1}})$.
For an elementary tensor $f=\bigotimes_i f_i$, a nontrivial lower
bound on $|\mu_t(f)|$ requires a nontrivial difference on each
side and thus a contact with some fixed compact $C_i\subset L_i$.
The finite common-trace property gives only finitely many such
$t$.  Bounded norms and density of elementary tensors show that
$f\mapsto(\mu_t(f))_t$ maps $C(K^{d+1})$ into $c_0(B_*)$.
The indicators of the isolated tuples
$(p^0_{t,0},\ldots,p^d_{t,0})$ give an isometric right inverse.
This produces the complemented copy, and evaluation in the
extra coordinates gives it in all higher powers.

The crucial AD-type condition is $(d+1)$-ary rather than pairwise: the simultaneous compact trace on all $d+1$ sides is finite, forcing the signed point masses $\mu_t$ to define a map into $c_0(B_*)$. The construction has weight $\mathfrak c$ and does not address weight $\omega_1$ or weak Lindelöfness in ZFC.
\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/banach-spaces/exact-finite-power-c0-complementation.md}{Full proof, manuscript 41}.

\subsection{Distributional chaos without a larger scrambled tuple}

J.~Li and P.~Oprocha, \emph{On $n$-scrambled tuples and distributional
chaos in a sequence}, \href{https://arxiv.org/pdf/1205.6859#page=14}{2012
preprint, Question 7.2}, and J.~Li and X.~Ye,
\emph{Recent development of chaos theory in topological dynamics},
\href{https://arxiv.org/pdf/1503.06425#page=18}{2015 survey, Problem 5},
ask for a compact dynamical system with an uncountable
distributionally 2-scrambled set but without any 3-scrambled tuple.
Their known example excludes an uncountable larger scrambled set,
not every larger tuple.  The survey records subsequent partial
work of Dole\v{z}elov\'a: an infinite compact example and an
uncountable but nonclosed invariant example.

We use Li--Oprocha's definitions. For $r\ge2$ distinct points $x_1,\ldots,x_r$ of a metric dynamical system $(X,T)$ and $t\in\mathbb N$, define $D_t=\max_{i<j}d(T^t x_i,T^t x_j)$ and $d_t=\min_{i<j}d(T^t x_i,T^t x_j)$. The tuple is $r$-scrambled if $\liminf_{t\to\infty}D_t=0$ and $\limsup_{t\to\infty}d_t>0$. It is distributionally $r$-scrambled if, for each $\varepsilon>0$, the set $\{t:D_t<\varepsilon\}$ has upper natural density one, and for some $\delta>0$ the set $\{t:d_t>\delta\}$ has upper natural density one. A set has the corresponding property if every tuple of $r$ distinct members does.
\begin{theorem}[Manuscript 50, ZFC]
For every integer $n\ge2$, there exist a compact metric space $X$ and a homeomorphism $T:X\to X$ such that $X$ contains a perfect distributionally $n$-scrambled set and no $(n+1)$-scrambled tuple.
\end{theorem}

\paragraph{Proof.}
Use the standard binary-tree AD family on $2^{<\omega}$: each branch $\xi\in2^\omega$ determines the set $A_\xi=\{\xi\upharpoonright k:k<\omega\}$ of its finite initial segments. Two distinct branches share only the initial segments before their first differing coordinate, so $A_\xi\cap A_\eta$ is finite for $\xi\ne\eta$.
Enumerate all ordered $(n-1)$-tuples of distinct strings of a common
length, in order of increasing length.  At event $m$ of length
$\ell_m$, assign to each branch $\xi\in2^\omega$ the value
$v_m(\xi)=j/(n-1)$ if its prefix is the $j$th string in the
ordered event, and $v_m(\xi)=0$ otherwise.  For $n=2$ the supports
of the nonzero event values form precisely the familiar
almost-disjoint branch family.  For each finite set of distinct
branches, at most $n-1$ of them have nonzero values at every
sufficiently late event.  For each set of exactly $n$ distinct branches
infinitely many events instead give all $n$ values
$0,1/(n-1),\ldots,1$.

Realize event $m$ in time by a ramp up of length $m$, a plateau
of length $P_m$, a ramp down of length $m$, and a common
zero gap of length $Z_m$.  Let $a_m$ denote its starting time,
and choose
\[
 P_m\ge m^2(a_m+2m+1),\qquad
 Z_m\ge m^2(a_m+2m+P_m+1).
\]
Each branch defines a sequence $x_\xi\in[0,1]^{\mathbb Z}$,
zero at negative times, by linear interpolation on the ramps,
the prescribed value on the plateau, and zero in the gap.
The map $\xi\mapsto x_\xi$ is continuous and injective.
Let $S=\{x_\xi:\xi\in2^\omega\}$ and let
\[
 X=\bigcup_{q\in\mathbb Z}T^qS\ \cup\
       \{c_b:b\in[0,1]\},
\]
where $T$ is the left shift and $c_b$ is the constant sequence
of value $b$. Equip the product with the normalized summable
metric $d(x,y)=\frac13\sum_{j\in\mathbb Z}2^{-|j|}|x(j)-y(j)|$.

Successive coordinate changes of $x_\xi$ tend uniformly to
zero at late times.  A sequence of shifts with bounded shifts
has a subsequence converging to a shift of one of the sequences $x_\xi$; if the
shifts tend to either infinity, every limit is constant.
Thus $X$ is closed in the compact product, $T|_X$ is a
homeomorphism, and $S$ is a perfect set.  Also uniformly in $\xi$,
\[
 d(T^t x_\xi,c_{x_\xi(t)})\longrightarrow 0,\qquad
 d(T^{t+q}x_\xi,T^t x_\xi)\longrightarrow0
 \quad(t\to+\infty)
\]
for each fixed $q\in\mathbb Z$: truncate the metric to a fixed
radius and telescope the coordinate differences.

For any $n$ distinct points of $S$, the long intervals of common zero values imply that the set of times at which the maximum pairwise distance is less than $\varepsilon$ has upper natural density one, for every $\varepsilon>0$.  On the infinitely many
separating plateaus furnished by their distinct prefixes, their
minimal mutual distance is larger than, say, $1/(3(n-1))$ on a proportion tending to one of the times up to the end of those plateaus.  This is the
distributional $n$-scrambling condition.

Now take any $n+1$ distinct points of $X$.  Two shifts of the same
sequence $x_\xi$ are asymptotic, excluding scrambling.  Two distinct constant
sequences prevent joint proximality.  In the remaining cases the nonconstant sequences correspond to distinct branches, with at most one constant sequence present.
If no constant is present, at least two of the corresponding unshifted sequences have value zero at
every sufficiently late time by the finite event-support bound;
the uniformly small shift errors imply that the minimum pair
distance tends to zero.  If the one constant is $c_b$, at least
one of the corresponding unshifted sequences has value zero at each late time.  When $b>0$ this
prevents joint proximality, and when $b=0$ the minimum distance
tends to zero.  All cases exclude an $(n+1)$-scrambled tuple.
\hfill$\square$

The slow ramps are needed to control the closure under all integer
shifts; using only the discrete event values without the interpolation would not establish the assertion about the entire
compact system.  The original questions and the 2015 review establish the formulation of the problem; subsequent targeted searches did not identify
the exact compact uncountable result.  This is not a claim of a
finite-alphabet, transitive, or minimal example.
\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/dynamical-systems/distributional-n-chaos-no-nplus1-scrambled.md}{Full proof, manuscript 50}.

\section{Independent results and the limits of methodological attribution}
\label{sec:independent-results}

Reviewing the proofs separated results that use AD combinatorics from those established by tools of other fields. Of the 141 entries, 75 showed no established AD-specific contribution in the proofs or available records and were placed in a separate independent-research index. A further 17 remain methodologically unresolved. These counts describe manuscripts rather than solved problems: the independent entries include multi-part results, partial advances, equivalent formulations, and alternative proofs of known theorems. They employ methods from operator algebras, forcing, probability, graph theory, harmonic analysis, and dynamics. Four examples illustrate their range. The underlying manuscripts have been independently checked by AI; historical priority remains provisional except where earlier work is explicitly credited.

\subsection{Simple AF algebras with identical coronas (entry 1)}

Question 4.19 of \emph{Corona rigidity} (Farah--Ghasemi--Vaccaro--Vignati,
2025, \href{https://doi.org/10.1017/bsl.2025.10084}{DOI}), attributed there
to Sakai and traced to Elliott's 1974 paper on derivations of matroid
$C^*$-algebras, asks whether simple separable nonunital $C^*$-algebras with
isomorphic coronas must be isomorphic. The question was still explicitly
discussed by Farah in December 2026 (arXiv:2612.19007v3, p.~2).
The archive's counterexample is stated and proved in Ye,
\emph{Nonisomorphic Simple AF Algebras with the Same Corona},
\href{https://hexagonmath.org/2701.01959v1}{Hexagon 2701.01959v1}
(3 January 2027).

\paragraph{Statement.}
There are countably infinitely many pairwise nonisomorphic simple separable
nonunital AF algebras with an identical simple corona corner.
Let $D=M_{2^\infty}$, $J=D\otimes\mathcal K$, and let $\tau$ be the
semifinite product trace. Choose projections $d_n\in D$ with trace $2^{-n}$ and put
\[
 p=\sum_{n\ge1}d_n\otimes E_{2n,2n},
 \qquad
 e_\ell=\sum_{j=1}^{\ell-1}1_D\otimes E_{2j-1,2j-1},
 \qquad
 A_\ell=(p+e_\ell)J(p+e_\ell),
\]
where $\ell$ ranges over positive odd integers and the infinite sum is strict
in the multiplier algebra. Since $e_\ell\in J$, all corona units have the
same quotient image $\overline p$, and the coronas identify with the
same corner $\overline p\,\mathcal Q(J)\,\overline p$.
The unique norm-one trace on $A_\ell$ has projection-value set
\[
 \ell^{-1}\mathbb Z[1/2]\cap[0,1),
\]
which distinguishes the odd scales. The increasing finite corner units have
traces $\ell-2^{-N}$, so the tail differences eventually compare below
every nonzero positive element; continuous scale and Lin's simple-corona
theorem give simplicity. The examples are all full hereditary subalgebras
of one stabilized CAR algebra and hence stably isomorphic: this does not
contradict Elliott's stable-UHF result.

The proof uses trace-scale perturbations and identities for multiplier-algebra corners rather than AD combinatorics. Changing a multiplier projection by a piece invisible in the quotient changes the trace scale of the original algebra without changing its corona. As noted in the 2025 survey, Elliott's stable result and Brown's multiplier-algebra isomorphism theorem leave the corona question open. We trace its explicit formulation to Elliott in 1974 rather than assigning an unverified earlier date to Sakai. Hexagon 2701.01959v1 is an unrefereed preprint.

\subsection{Hadwin's converse conjecture (entry 2)}

Hadwin, \emph{Maximal nests in the Calkin algebra}, Proc. Amer. Math. Soc.
126 (1998), 1109--1113
(\href{https://doi.org/10.1090/S0002-9939-98-04233-6}{DOI}), proved that CH
implies all maximal nests of projections in the Calkin algebra are
order-isomorphic. His conjectured converse is explicitly recorded by
Wofsey, \emph{$\mathcal P(\omega)/\mathrm{fin}$ and projections in the
Calkin algebra}, arXiv:math/0702309 (2007; published 2008), introduction
and Corollary 1.6; see also Farah--Wofsey, \emph{Set theory and operator
algebras}, LMS Lecture Note Ser. 406 (2012), Conjecture 5.37.

\paragraph{Statement.}
If $V\models\mathrm{CH}$ and $G$ is
$\operatorname{Add}(\omega,\omega_2)$-generic, then in $V[G]$ the continuum
is $\aleph_2$ and any two maximal projection nests in the ordinary Calkin
algebra are order-isomorphic. The same research manuscript constructs a
diagonal maximal nest and a maximal nest generating a masa.
The proof uses continuous reading of Cohen names, the inability of
countable Cohen forcing to fill a fixed old unfilled cut, reflection of
split cuts from independent coordinate sets, and a back-and-forth
classification of chains. The projection-valued extension of the
Boolean-chain argument requires closed finite-coordinate norm constraints
and a ground projection extraction. Although this is a genuine application of set theory to operator algebras, its core comes from linear orders and Cohen forcing rather than AD families. Wofsey's opposite consistency result, also realized with continuum $\aleph_2$ over a suitable GCH ground model, shows that the continuum value alone does not decide order-uniqueness of maximal Calkin nests. No claim is made regarding unitary equivalence or automorphic extensions of the order isomorphisms. This is a relative-consistency result.

\subsection{Stochastic domination for contact processes (entry 127)}

Liggett--Steif, \emph{Stochastic domination: the contact process, Ising
models and FKG measures}, Ann. Inst. H. Poincar\'e Probab. Statist. 42
(2006), 223--243
(\href{https://doi.org/10.1016/j.anihpb.2005.04.002}{DOI};
arXiv:math/0504530, 26 April 2005), \S8, Questions 3 and 4, ask about
percolation and product-measure domination for symmetric contact processes
on bounded-degree infinite graphs. Question 5, concerning preservation of
the density at a fixed infection rate from a half-line to all graphs, is
strictly stronger and is not answered by the following result.

\paragraph{Statement.}
For every integer $D\ge2$ and $0<\rho<1$, there is
$\Lambda(D,\rho)<\infty$ such that, for every infinite connected graph
$G$ of maximum degree at most $D$ and $\lambda\ge\Lambda(D,\rho)$,
the upper invariant measure of the symmetric contact process with unit
recovery rate and rate $\lambda$ on each oriented edge stochastically
dominates independent Bernoulli site percolation of density $\rho$.
In particular it percolates at high infection rate whenever
$p_c^{\rm site}(G)<1$. This gives the simultaneous uniform version of
Question 4 and its Question 3 consequence.

The construction replaces the graph by a spanning tree and permutes its
directed darts by cyclic successor at the head vertex. No orbit of this
permutation is finite: a finite closed dart orbit would cross each tree
cut equally in both directions and hence use a nonempty cyclically invariant
set of neighbors at every vertex it visits, forcing it to visit the whole
infinite tree. The orbits thus form copies of $\mathbb Z$, with at most
$D$ representatives of any physical vertex.

For a primitive event of success probability $c$ used by $m$ bond tests,
the OR of $m$ independent Bernoulli variables of parameter
$1-(1-c)^{1/m}$ has probability $c$. Conditioning their product law on
the OR permits coupling each of these flags below the primitive event.
In a discretized Harris construction each no-recovery event is used by
at most $3D$ tests and each directed infection event by one. Independent
flags yield independent oriented percolation on the dart orbits, with
bond parameter at least
\[
 (1-e^{-\lambda\delta})
 \left[1-(1-e^{-\delta})^{1/(3D)}\right]^2,
 \qquad \delta=\lambda^{-1/2},
\]
which tends to one. Every open abstract path is physically certified.
For the upper row law of oriented percolation, the conditional
correlation theorem of van den Berg--H\"aggstr\"om--Kahn (2006,
Theorem 3.2), Durrett's high-parameter exponential extinction bound
(1984, \S10), and the Liggett--Steif one-dimensional domination
criterion (Theorem 1.2) give a nonzero product density at one high
parameter. Independent unions of sufficiently many such processes yield
arbitrarily high density as the parameter approaches one. Finally choose
one distinct dart representative per physical vertex and project the
coupling. The argument uses a uniform bound on the number of tests using each primitive event, rather than AD intersection estimates.

The finite-graph extinction-time theorem of Mountford--Mourrat--Valesin--Yao
(2016) and van den Berg--Bethuelsen's space-time domination results
(arXiv:1606.08024) concern distinct questions. The latter addresses
selected subsets in space-time, not the exact uniform all-graph fixed-time
conclusion above.

\subsection{Exact recurrence for anisotropic planar random walks (entry 75)}

Cs\'aki--F\"oldes--R\'ev\'esz, \emph{Some results and problems for
anisotropic random walks on the plane}, Fields Inst. Commun. 76 (2015),
55--75, arXiv:1501.02966, Conjecture 1.1, proposed a converse to their
recurrence sufficient condition. Cs\'aki--F\"oldes, \emph{Some open
questions about the anisotropic random walks}, Entropy 26 (2024), 1082
(\href{https://doi.org/10.3390/e26121082}{DOI}), \S2, Question 1,
explicitly asks for an exact criterion.

\paragraph{Statement.}
At height $j\in\mathbb Z$, assign probability $p_j$ to each vertical
direction and $1/2-p_j$ to each horizontal direction, where
$0<p_j\le1/2$ and at least one $p_j<1/2$. Write
$S(n)=\sum_{|j|\le n}p_j^{-1}$. Then
\[
 \text{recurrence}\quad\Longleftrightarrow\quad
 \sum_{n\ge1}\frac1{\sqrt{nS(n)}}=\infty.
\]
No ellipticity, symmetry across height zero, or growth regularity is
assumed. For instance
$p_j=[2(1+(\log(2+|j|))^{3/2})]^{-1}$
gives a recurrent walk with $\sum_n S(n)^{-1}<\infty$, refuting the
2015 conjectured converse. More generally, if the vertical probabilities are comparable to $(\log(2+|j|))^{-\beta}$ with $\beta>0$, the new criterion gives recurrence precisely for $\beta\le 2$, whereas the earlier sufficient test reaches only $\beta\le 1$.

Here the proof uses the original conductance representation
$c_j=(2p_j)^{-1}-1$ horizontally, unit vertical conductance, and horizontal
Fourier decomposition. At $t=2(1-\cos\theta)$, the inverse Green
integrand is the capacity
\[
 E(t)=\inf_{\substack{f(0)=1\\ f\ \text{finitely supported}}}
 \left(\sum_j|f(j+1)-f(j)|^2+t\sum_jc_j|f(j)|^2\right).
\]
With $C(n)=\sum_{|j|\le n}c_j$ and
$r(t)=\min\{n\ge1:tnC(n)\ge1\}$,
a telescoping Cauchy--Schwarz estimate gives $E(t)\ge 1/(4r(t))$;
a tent function gives $E(t)\lesssim r(t)^{-1}$. Integrating the integer
tails of $r(t)$ over $\theta$ yields the series
$\sum_n(nC(n))^{-1/2}$. Replacing $C(n)$ by $S(n)$ does not alter the
divergence criterion, including the case $C(n)\lesssim n$ along a
subsequence. This proof avoids assumptions on ratios of conductances at neighboring heights
and uses only the native spectral and electric network framework.
Br\'emont's related stratified-environment theorems use uniform positivity
of local probabilities (e.g.\ 2019 Hypothesis 1.1); they do not directly
cover the logarithmic counterexample $p_j\to0$. The exact unrestricted
priority remains provisional.

\subsection{Previously solved questions and restricted follow-ups}

The catalogue also retains alternative proofs of previously solved problems, with credit to prior work. Entry 48 on the descriptive complexity of irrational-rotation rigidity (Badea--Grivaux--Matheron, Question 6.5) credits the stronger Hexagon preprint 2612.10250v1 of 28 December 2026. Entry 132 on the multidimensional Constantin--Lax--Majda problem credits Bianchini--Elgindi, \emph{Finite-time singularity formation for scalar stretching equations}, Nonlinearity 38 (2025), 075003 (arXiv:2407.16450, \S2.1.3). Their earlier work resolves Kiselev's original Question 6 for a composition of two Riesz transforms; our odd-kernel, two-lobe argument records a different restricted mechanism. Two further alternative proofs of known results were omitted from the 141-entry index: logarithmic hierarchical percolation (B\"aumler--Hutchcroft 2025, arXiv:2512.12124, Theorem 1.3) and isometric ultra-roots of Banach lattices (de Hevia et al., arXiv:2310.02196v2, Theorem 4.4 and \S4.1). Recent 2023--2025 questions of Grivaux--Matheron--Menet appear as a separate bonus note.

The appendix gives the 75 independent entries and 17 methodologically unresolved entries separately, with mathematical scope distinct from priority status. Two major motivating questions in the archive, the exact consistency strength of the Banach--Mazur separable quotient problem and universality of the standard Calkin algebra without CH, remain open. The entries bearing on them record partial advances, not solutions.

\section{What transfers, and what does not}
The examples above use finite-intersection bounds together with analytical or algebraic arguments for the particular problem. In Section 2.1, finite intersections imply that products of the associated projections lie in the hereditary algebra; the corresponding GNS vectors are orthogonal, and Bessel's inequality then yields the required projection. Section 2.2 combines almost-disjointness with the matrix acceptance criterion and the Schur property to control operators on the AD-generated Banach space. In Section 2.4, finite common traces across $d+1$ factors imply that the family of signed point evaluations defines an operator into $c_0(B^*)$. Section 2.5 combines branch separation with slowly varying time ramps to control the limits of shifted sequences. These conclusions require their respective additional hypotheses and arguments; almost-disjointness alone does not imply them. Meeting properties and ideal comparisons provide other ways of formulating the precise combinatorial conditions used in the linked proofs.

The two major open problems in the archive illustrate the limits. Embedding a prescribed $C^*$-algebra, even one of density $\mathfrak c$, does not settle universality of the standard Calkin algebra without CH; the target includes every algebra of density at most $\mathfrak c$ in the final model. Establishing an upper consistency bound for the separable quotient statement likewise does not determine its exact consistency strength. Neither question is counted as solved here.

Retaining the independent manuscripts in a separate catalogue preserves their mathematical content without attributing it to AD theory. A result is classified as an application of AD methods only when its proof uses an AD construction or explicitly adapts a specified AD argument, not merely because the theorem emerged during a research program organized around that theme.

\section*{AI use and verification}
This survey and the underlying research manuscripts were produced primarily with AI systems, including mathematical exploration, proof drafting, independent AI checks, method classification, and copy editing with Gemini Carbon. The named author is the human submitter. No independent human verification, external human refereeing, or formal certification of the proofs in this survey is claimed. Readers relying on a result should verify the linked manuscript and the cited primary literature directly.

\appendix
\section{Audited research catalogue}
\label{app:catalogue}
The following 141 numbered entries retain the historical index order within each provenance class. Each entry is a manuscript, not necessarily a distinct resolved original question. The result and status refer to the stated scope in the linked draft; independent AI checking does not establish external peer review or priority. All links are pinned to the dated public repository snapshots. Companion manuscripts linked from the primary note are not counted again.
\subsection{Direct AD-related techniques (26 entries)}
\begin{itemize}[leftmargin=0pt,label={},itemsep=0.8em]
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/sakai-fixed-hereditary-tensor-coronas-ad-sequential-rigidity.md}{7. Sakai 1971 / Corona Rigidity Q4.21, fixed-factor refinement}}\\
AD strict-sequence rigidity and fixed hereditary factor for exact simple corona targets. \emph{Status:} Complete stated theorem; not an unrestricted first solution; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-varying-fiber-pullbacks.md}{10. Nonseparable Calkin realization}}\\
ZFC varying exact fibers over common separable exact base; under Boolean universality arbitrary separable character fibers over large zero-dimensional base; relative \ensuremath{\sigma}-centered extension for arbitrary embedded base and \ensuremath{\leq}c separably representable fibers. \emph{Status:} The stated structural theorems are proved; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-bernoulli-permutation-crossed-products.md}{11. Nonseparable Calkin realization}}\\
ZFC reduced crossed products for all countable groups, arbitrary stabilizers and factorwise tensor actions, with fixed regular group representation. \emph{Status:} Complete stated theorem; general universality open; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-varying-separable-tensor-factors.md}{12. Vaccaro 2019 thesis Q2.0.5}}\\
Arbitrary continuum families of separable unital tensor factors in standard Calkin. \emph{Status:} Complete ZFC negative answer to failure conjecture; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-ccr-general-phases-graph-rectangle-rank.md}{16. Nonseparable graph CCR and phase realization}}\\
Exact graph and phase criterion, Q-set/rectangle rank universality. \emph{Status:} Complete stated theorems; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-relative-full-free-amalgamation.md}{18. Relative Calkin embedding extension}}\\
Relative free amalgamation below $\mathfrak p$ for specified compatible embeddings; continuum-preserving \ensuremath{\sigma}-centered star amalgamation even for arbitrary-density nonseparable attachments and nonsplit prescribed embeddings. \emph{Status:} Complete stated theorems; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-oca-tall-meager-ideals-and-o2-reduced-power.md}{19. OCA and reduced-power embedding obstruction}}\\
OCA alone excludes \ensuremath{O_{2}}-bearing reduced powers and tall meager ideal cases. \emph{Status:} Complete stated theorem; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-locally-split-o2-luzin-relative-nonextendability.md}{20. Relative Calkin extension and local splitting}}\\
ZFC inequivalent locally split \ensuremath{O_{2}}-stable embeddings and relative nonextendability, including absolute obstruction to extending an elementary type under \ensuremath{\omega_{1}}-preserving forcing. \emph{Status:} Complete stated theorem; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-prescribed-fibers-quotient-universality.md}{21. Calkin masa fibers}}\\
Under p=c, exact prescribed compact fibers and quotient-universal masa. \emph{Status:} Complete stated theorems; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/banach-spaces/nonseparable-quotient-indecomposable-under-CH.md}{22. Aiena--Ch\={o}--Gonz\'{a}lez, Problem 2.4 (2017)}}\\
CH gives a nonseparable quotient-indecomposable real Banach space; all countable families of infinite-dimensional weak-star closed dual subspaces have infinite-dimensional intersection. \emph{Status:} Fixed-space CH preparation remains QI after arbitrary Cohen additions; complete relative-consistency proof; independent AI review; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/koszmider-laustsen-q46-ii.md}{26. Koszmider--Laustsen, Question 46 (arXiv 2020; published 2021)}}\\
Exact isometrically split realization of every commutative separable unital C*-algebra C(K); subhomogeneity necessary for separable C*-algebras; exact classification of B(E) for separable E (finite dimension or E\ensuremath{\cong}\ensuremath{c_{0}}), completing (iii). \emph{Status:} ZFC proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/algebra/group-theory/protasov-covering-spectrum.md}{28. Protasov, Problem 3 (2010)}}\\
The full nonzero covering spectrum of every infinite group, including singular cardinal values. \emph{Status:} ZFC proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/measure-theory/absolute-negligibility-and-measure-extensions.md}{30. Kharazishvili, Problems 2, 4, 9--12, 14 (2013); earlier formulations in 2001, 2005 and 2006}}\\
Absolute negligibility partitions and absolute nonmeasurability in all uncountable groups; product and containment theorems. \emph{Status:} ZFC proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/banach-spaces/exact-finite-power-c0-complementation.md}{41. Dow--Junnila--Pelant (2009); Candido--Koszmider (2015/2016), published p. 214}}\\
For each d\ensuremath{\geq}1 a scattered compact K of weight c with complemented \ensuremath{c_{0}}(\ensuremath{\omega_{1}}) in $C(K^m)$ exactly for m>d, and complemented \ensuremath{c_{0}}(c) above the cutoff; d=1 separates half-pcc and weak-pcc in ZFC. \emph{Status:} ZFC proof independently checked twice; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/banach-spaces/block-respecting-non-schur-filter.md}{44. Avil\'{e}s L\'{o}pez--Cascales Salinas--Kadets--Leonov, \S{}\S{}3, 6 (2007)}}\\
ZFC Borel block-respecting filter without even the almost Schur property; CH Q-point counterexample; fixed Kat\v{e}tov obstruction and explicit filter bases. \emph{Status:} ZFC and CH proofs independently checked twice; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/banach-spaces/ell-infinity-coordinate-kernel-meeting.md}{46. Gonz\'{a}lez, MathOverflow Question 180229 (2014)}}\\
ZFC negative for arbitrary uncountable \ensuremath{\Gamma}, independence at \ensuremath{\omega_{1}} for an uncountable coordinate kernel; exact infinite-coordinate threshold \ensuremath{\kappa}<c or m(\ensuremath{\kappa})>\ensuremath{\kappa}. \emph{Status:} ZFC and consistency proofs independently checked twice; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-masa-no-local-lift-shelah-steprans.md}{47. Shelah--Stepr\={a}ns, Question 2 (2011), p.78}}\\
ZFC abelian C*-subalgebra whose every masa extension has no nonzero corner even abstractly isomorphic to the quotient of a Hilbert-space masa; Q2/Q3 are not equivalent by the original Q3 consistency obstruction. \emph{Status:} Complete ZFC proof independently checked twice; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/dynamical-systems/distributional-n-chaos-no-nplus1-scrambled.md}{50. Li--Oprocha, Question 7.2 (2012); Li--Ye, Problem 5 (2015)}}\\
For every n\ensuremath{\geq}2 a compact homeomorphism with a perfect distributionally n-scrambled set but no (n+1)-scrambled tuple; n=2 extremal DC1. \emph{Status:} ZFC proof independently checked twice; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/algebra/group-theory/singular-thin-partitions-eventually-different-independence.md}{57. Protasov (2011), exceptional singular case, reiterated Protasov--Slobodianiuk (2013)}}\\
Exact eventual-difference criterion for all abelian groups, relative independence for every exceptional abelian parameter cf \ensuremath{\kappa}=\ensuremath{\gamma^{+}}; necessary condition and local Cayley criterion for arbitrary groups. \emph{Status:} ZFC and consistency proofs independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/banach-spaces/scp-not-higher-cardinal-complementation-good-scale-ad.md}{60. Plichko, Problem 6.1 (2012), p.208}}\\
Under square at a countable-cofinality singular \ensuremath{\kappa}, a height-three monolithic C(K) has SCP but not \ensuremath{\kappa}-CP; relative ZFC negative answer at $\kappa=\aleph_\omega$. \emph{Status:} Consistency proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/gelfand-theory-postliminal-homogeneous-uniqueness.md}{86. Choukri--Illoussamen--Runde, \S{}6 Q1--Q4 (2002)}}\\
Original axioms: all postliminal C*-algebras have unique Gelfand theory; unital homogeneous positive, nonunital negative; postliminal-target Q1 positive; Q2 extension property false via credited Choi--Farah--Ozawa Luzin-gap operator algebra. Distinguishes modified 2009 definitions. \emph{Status:} Proofs independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-cohen-edge-definable-ccc-tail-obstruction.md}{95. FKV \S{}5.3 (2018/2019), models with nonembeddable algebras}}\\
After adding edge-indexed Cohen reals at \ensuremath{\lambda}>\ensuremath{\omega_{1}}, a particular density-\ensuremath{\lambda} abelian C*-algebra remains nonembeddable in the standard Calkin algebra in the forcing extension through any finite-support iteration of real-coded Suslin ccc posets, even dependent codes; $c=\lambda$ when $\lambda^\omega=\lambda$ and tail length $\leq\lambda$. Extended to arbitrary further no-new-real forcing and to countable-support Sacks products conditional on final $|\lambda|>\omega_1$. \emph{Status:} Complete stated theorems; independent AI review; no unconditional non-CH Sacks model or universal negative claim.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-stable-multiplier-compact-route-classification.md}{99. FKV \S{}5.3 (2018/2019), necessary conditions and particular constructions}}\\
The corona of every nonzero stable $\sigma$-unital C*-algebra contains continuum many isometries with pairwise orthogonal ranges and common initial projection equal to the corona unit; exact classification of multiplier-induced compact-image embeddings; complete order embedding into the standard Calkin algebra with no nonzero multiplicative corner and uniformly approximately satisfiable but omitted \ensuremath{\omega_{1}}-type in a Cohen model. \emph{Status:} Complete stated theorems; independent AI review; not a general Busby obstruction or global universality solution.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-O2-common-fiber-c0-amalgamation.md}{103. FKV \S{}5.3, amalgamation along copies of $O_2$}}\\
Given at most continuum many unital C*-algebras that individually embed into the Calkin algebra and contain prescribed unital copies of $O_2$, the algebra of families differing from a common $O_2$ element by a norm-$c_0$ family also embeds. The linked work allows non-MF factors of density $\mathfrak c$ and gives extensions to specified compact bases and semisplit common quotients under additional hypotheses. \emph{Status:} The stated ZFC theorem is proved; independent AI review; no general compact-base or all-source universality claim.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-O2-relative-Boolean-Luzin-gap-absolute-nonextension.md}{104. FKV \S{}5.3, fixed-embedding extension obstruction}}\\
A fixed split \ensuremath{O_{2}} commutant has an \ensuremath{\omega_{1}}-sized orthogonal projection gap with no separator in the full Calkin in any \ensuremath{\omega_{1}}-preserving extension, although every countable subgap extends exactly. \emph{Status:} The stated theorem is proved; independent AI review; no obstruction to selectively chosen embeddings or global universality claim.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-tailored-semisplit-root-continuum-cuntz-absorption.md}{114. FKV \S{}5.3 companion, relative extension}}\\
$\sigma$-centered forcing adds continuum many isometries with pairwise orthogonal ranges that commute with the prescribed subalgebra; exact UCP lift restoration for separable nuclear factors and countable limits. \emph{Status:} The stated partial result is proved; independent AI review; not global universality.
\end{itemize}
\subsection{Specific AD-inspired approaches and analogues (16 entries)}
\begin{itemize}[leftmargin=0pt,label={},itemsep=0.8em]
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/banach-spaces/sq-low-density-and-nonch-negative.md}{24. Banach--Mazur separable quotient problem}}\\
Every infinite-dimensional Banach space of density at most $\omega_1$ has an infinite-dimensional separable quotient if and only if $\operatorname{non}(\mathcal M)>\omega_1$; a non-CH model with a counterexample. \emph{Status:} The stated theorem is proved; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/banach-spaces/sq-fixed-ground-repair-category-dichotomy.md}{25. Banach--Mazur separable quotient problem}}\\
Category dichotomy for fixed ground-model Banach space repair. \emph{Status:} The stated theorem is proved; not unrestricted SQ; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/dynamical-systems/nilsequence-interpolation-strict-hierarchy.md}{29. Le, Conjecture 1.8 (2019), reiterated in 2024 as Question 8.2}}\\
Strict hierarchy at every finite step: (k+1)-step interpolation without k-step interpolation. \emph{Status:} ZFC proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/harmonic-analysis/ip-sets-not-lust-piquard.md}{33. Lef\`{e}vre--Li--Queff\'{e}lec--Rodr\'{i}guez-Piazza, Remark 1 question (2004); Lef\`{e}vre--Rodr\'{i}guez-Piazza Q2 (2009)}}\\
No infinite IP-set is Lust-Piquard; Bohr-closed counterexample and extension to every compact abelian group. \emph{Status:} ZFC proof independently checked twice; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/harmonic-analysis/wap-interpolation-approximability.md}{35. Filali--Galindo, Question 2 (2013)}}\\
Explicit negative unrestricted answer for metrizable locally compact groups; standalone discrete/SIN positive proofs with attribution. \emph{Status:} Complete proof independently checked twice; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/banach-spaces/weak-lebesgue-property-exact-nonSN.md}{54. Rodr\'{i}guez, Problem 3.2 (2016/2017); Mart\'{i}nez-Cervantes (2016), Th. 2.8/2.12}}\\
Exact WLP threshold \ensuremath{\kappa}<non(SN) for \ensuremath{\ell_{p}}(\ensuremath{\kappa}), 1<p<\ensuremath{\infty}, and \ensuremath{c_{0}}(\ensuremath{\kappa}); for every probability space and $1\leq p<\infty$, $L_p$ has WLP if and only if $\operatorname{dens}(L_p)<\operatorname{non}(\mathrm{SN})$; exact measure criterion for WLP of $C(K)^*$. \emph{Status:} ZFC proofs independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/algebra/group-theory/thin-completion-descriptive-complexity.md}{63. Banakh--Lyaskovska, Question 7.4 (2010/2011), journal p.754}}\\
ZFC $\Pi^1_1$-completeness for thin completion on \ensuremath{\mathbb Z}; every countably infinite abelian group classified by 2G infinite ($\Pi^1_1$-complete) or finite ($\Pi^0_3$-complete). \emph{Status:} ZFC proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/measure-theory/fremlin-universal-convex-selector-hilbert.md}{67. Fremlin \S{}2E(a) (2011/2012); Rodr\'{i}guez Problem 2.9 (2016/2017)}}\\
ZFC no universal scalar-measurable selector for even finite convex simplices of \ensuremath{\leq}3 vertices in \ensuremath{\ell_{2}}(\ensuremath{\omega_{2}}); exact Hilbert density threshold. \emph{Status:} Proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/harmonic-analysis/real-complex-unconditional-constants-six-frequencies.md}{85. Neuwirth, \S{}6(1) (2001), reiterated 2007}}\\
Six explicit positive integer frequencies with real unconditional constant <3/2\ensuremath{\leq}complex unconditional constant; finite simultaneous phase approximation. \emph{Status:} Earlier stronger/minimal four-frequency result: Peng--Tang--Zheng, Hexagon 2612.08498v1 (Dec. 26, 2026); alternate six-frequency example only.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-reduced-graph-products-all-letter-qca.md}{92. FKV \S{}5.3 (2018/2019), embeddings of particular classes}}\\
Continuum-preserving \ensuremath{\sigma}-centered realization of full reduced norms for two-sided F\ensuremath{\sigma}-coded graphs with arbitrary varying factors having faithful separable GNS representations; prescribed split embedding may be retained in second step. \emph{Status:} Complete stated theorem; independent AI review; not global universality.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-higher-arity-universal-relations-radial-transitions.md}{93. FKV \S{}5.3 (2018/2019), embeddings of particular classes}}\\
ZFC Calkin embeddings for graph-pattern zero-compatible constraints and independently coded finite-arity radial-stable universal relations; sources need not be faithfully separably representable. Under \ensuremath{q_{0}}=c this applies to all final input structures of the stated classes. \emph{Status:} Complete stated theorems; independent AI review; not global universality.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-arbitrary-norm-multicone-q0.md}{94. FKV \S{}5.3 (2018/2019), embeddings of independent multicones}}\\
Every independent multicone of an arbitrary unital C*-algebra generated by \ensuremath{\leq}\ensuremath{q_{0}} contractions embeds into the standard Calkin algebra; if $q_0=\mathfrak c$, the independent multicones associated with every unital C*-algebra of density at most $\mathfrak c$ embed in the standard Calkin algebra. Exact slice obstruction and non-\ensuremath{\sigma}-unital evaluation kernel. \emph{Status:} Complete stated theorem; independent AI review; evaluation quotient A itself not solved.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-all-directed-graph-algebras-stable-coronas.md}{101. FKV \S{}5.3 (2018/2019), embeddings of particular classes}}\\
Every ordinary directed-graph C*-algebra on at most continuum many vertices and edges embeds in one fixed $O_c$ corner, hence in the corona of every nonzero stable $\sigma$-unital C*-algebra, in ZFC. All continuum-sized ultragraph algebras embed in the standard Calkin algebra iff Q is Boolean-universal at c; Grzech's non-CH model therefore gives universality for ultragraph algebras of the stated size. In the same model the linked work also treats bounded subhomogeneous algebras of density at most $\mathfrak c$ and trivial fields with a fixed separable MF fiber over compact bases of weight at most $\mathfrak c$. \emph{Status:} Complete stated theorems; independent AI review; not general Calkin universality or a historical priority claim.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/probability/zerner-2011-interpolation-percolation-stationary-disjoint-paths.md}{110. Zerner Open Problem 6 (2010 preprint; EJP 2011)}}\\
Necessary and sufficient criterion $\sum_x\exp(-\varepsilon\lambda_x)<\infty$ for every \ensuremath{\varepsilon}>0; construct a vertical-translation-stationary, locally finite infinite ensemble of continuous interpolants with disjoint vertical ranges. \emph{Status:} Complete proof; independent AI review; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/algebra/group-theory/benjamini-cyr-procaccia-tessler-2010-heisenberg-harmonic-labeling.md}{113. Benjamini--Cyr--Procaccia--Tessler Question 4, Heisenberg case (2010 preprint; 2013 journal)}}\\
Harmonic bijections for both usual Heisenberg generating sets; suitable Cayley graph for every finitely generated group surjecting onto \ensuremath{Z^{2}}. \emph{Status:} Proof of the stated result; independent AI review; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/geometry/stein-2011-topological-tree-packing-p523-clopen-partitions.md}{116. Stein Problem 5.2.3 (2011)}}\\
Arbitrary vertex/end partition criterion fails even for one spanning tree; exact equivalent criterion with finite clopen partitions. \emph{Status:} Complete proof; independent AI review; priority provisional.
\end{itemize}
\subsection{Foundational and adjacent AD questions (7 entries)}
\begin{itemize}[leftmargin=0pt,label={},itemsep=0.8em]
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/general-topology/countable-products-of-nyikos-scale-spaces.md}{27. Gruenhage, Problem 12 (2006), with a consequence for Problem 11}}\\
Countable mixed products of monotone bounding-scale compactifications are productively Fr\'{e}chet. \emph{Status:} ZFC proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/banach-spaces/rosenthal-index-ad-split-interval.md}{37. Cabello S\'{a}nchez--Castillo--Marciszewski--Plebanek--Salguero-Alarc\'{o}n, Problem 7.10 (2019/2020), both parts}}\\
For canonical split-interval AD perturbations with Borel $\Delta^0_\beta$ labels (\ensuremath{\beta}\ensuremath{\geq}3), the space of restrictions $C_Q(L^\theta)$ is $\Pi^0_{\beta+10}$; Rosenthal index \ensuremath{\leq}\ensuremath{\beta}+10. \emph{Status:} ZFC proof independently checked twice; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/banach-spaces/mad-omega1-separable-complementation-ferrer.md}{45. Ferrer, Questions 1--2 (2017), p.35}}\\
CH gives a MAD on \ensuremath{\omega_{1}} with separable complementation and no countable domain almost containing uncountably many members of the MAD family; a>\ensuremath{\omega_{1}} forces both opposite answers. \emph{Status:} Both independence directions independently checked twice; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/general-topology/baire-ideals-complete-metric-characterization.md}{49. Avil\'{e}s--Kadets--P\'{e}rez--Solecki, public 2016 manuscript, Definition 2.2 question}}\\
An ideal is Baire on all nonempty complete metric spaces if and only if it is countably generated; an ideal generated by an infinite AD family is Baire on all Polish spaces if and only if the family's cardinality is less than $\operatorname{cov}(\mathcal M)$. \emph{Status:} ZFC proof and public manuscript scope independently checked twice; final journal body not checked, priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/set-theory/ideals/erdos-ulam-rudin-blass-density-counterexample.md}{56. Kwela, Problem 1 (2017/2018), journal p.129}}\\
Tall Borel generalized density ideal exactly Rudin--Blass equivalent to the density-zero ideal but not Erd\H{o}s--Ulam; also refutes Kat\v{e}tov equivalence characterization. \emph{Status:} ZFC proof independently checked twice; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/banach-spaces/guzman-hrusak-2013-q80-three-luzin-no-two-ma-entangled-product-ad.md}{140. Hru\v{s}\'{a}k--Guzm\'{a}n Q2.11 (2013), reiterated Guzm\'{a}n--Hru\v{s}\'{a}k--Koszmider Q80 (JFA 2023)}}\\
Relative consistency of full $\mathrm{MA}+\neg\mathrm{CH}$ with a 3-Luzin AD family without any 2-Luzin gap using entangled product-prefix AD. \emph{Status:} Complete foundational AD separation (not a cross-field transfer); independent AI review; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/banach-spaces/lambie-hanson-schrittesser-2026-q43-zfc-hausdorff-gap-ad-tree.md}{141. Lambie-Hanson--Schrittesser Q4.3 first question (2026)}}\\
ZFC generalized AD family of size $2^{\omega_1}$ on $\beta\omega\setminus\omega$ via Hausdorff-gap reservoir tree; Banach injective-dimension consequence under explicit cardinal inequality. \emph{Status:} Complete first open subquestion in generalized AD theory; independent AI review; no full injective dimension or $2^c$ claim; priority provisional.
\end{itemize}
\subsection{Provenance unresolved (17 entries)}
\begin{itemize}[leftmargin=0pt,label={},itemsep=0.8em]
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/vaccaro-2018-metric-bicommutant-below-p.md}{8. Vaccaro (2018/2020), \S{}3.3 final paragraph, p.630}}\\
Relative bicommutant for every unital A\ensuremath{\subset}Q with dens(A)<p; simultaneous exact commutator-distance formula. \emph{Status:} Complete affirmative proof independently checked twice; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-universal-regular-embedding-forcing-fkv52.md}{9. Farah--Katsimpas--Vaccaro (2018/2019), \S{}5.2}}\\
Functorial Knaster Calkin-embedding forcing with regular restrictions for all C*-algebras, including old suborders across forcing extensions; refinements giving locally semisplit embeddings at density $\mathfrak c$ and locally split embeddings after stabilization. \emph{Status:} Complete alternative $E_A$ functor; old-filter genericity and \S{}5.3 final-model universality unresolved; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-nonch-universal-reduced-power-locally-mf.md}{15. Non-CH universal representation}}\\
Fixed reduced power universal at c; the standard Calkin algebra universal for locally MF algebras in same model. \emph{Status:} Partial general Calkin universality; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/measure-theory/ergodic-maximal-weight-lebesgue-extensions.md}{31. Kharazishvili, 2007 invariant exact-null question and 2013 Problems 5--6}}\\
ZFC maximal-weight isometry-invariant ergodic Lebesgue extension; CH invariant exact-null and relative consistency of maximal-weight exact-null. \emph{Status:} ZFC and forcing proofs independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/banach-spaces/ext2-c0-martin-axiom-independence.md}{32. Cabello S\'{a}nchez--Castillo--Garc\'{i}a (2019/2021), reiterated by Lambie-Hanson--Schrittesser (2026) Q4.2}}\\
$\mathrm{MA}_{\kappa}$ implies $\operatorname{Ext}^{n}(E,c_0)=0$ for finite $n\geq 2$ and $\operatorname{dens}(E)\leq\kappa$ (the version of $\mathrm{MA}_{\kappa}$ for $\sigma$-linked posets suffices when $\kappa\leq\mathfrak c$); nonvanishing at \ensuremath{c_{0}}(\ensuremath{\omega_{1}}) in wide Cohen/random extensions of CH; exact minimum density c under MA. \emph{Status:} Complete proof independently checked twice; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/algebra/group-theory/protasov-sparse-partition-and-covering.md}{34. Protasov, Questions 1--2 (2012), reiterated in 2015}}\\
Exact sparse partition number \ensuremath{\eta}(G)=min\{\ensuremath{\kappa}\ensuremath{\geq}\ensuremath{\omega}: |G|\ensuremath{\leq}\ensuremath{\kappa^{+}}\}; cov(A)=|G| for every nonempty sparse A. \emph{Status:} ZFC proof independently checked twice; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/banach-spaces/overcomplete-ladder-system-ordinal-intervals.md}{38. Koszmider, Questions 46 and 48 (2020/2021); ladder question reaffirmed December 2022}}\\
A ZFC overcomplete set for Pol's ladder system C(K), every C([0,\ensuremath{\xi}]) with \ensuremath{\xi}<\ensuremath{\omega_{2}}, and a broader measure-capturing compact class. \emph{Status:} Complete proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/banach-spaces/valdivia-nikodym-ch-counterexample.md}{39. Valdivia, Problem 1 (2013), reiterated in 2022 and 2025}}\\
CH alone implies a Boolean algebra with the Nikod\'{y}m property but not the strong Nikod\'{y}m property; the universal implication is not provable in ZFC relative to its consistency. \emph{Status:} Complete consistency-counterexample proof independently checked twice; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/measure-theory/ideal-limit-sigma-additivity-rudin-blass.md}{43. Boccuto--Dimitriou--Papanastassiou, p.25 open problem (2011); Avil\'{e}s et al., WC1 filters (2007)}}\\
On \ensuremath{\sigma}-algebras, exact universal \ensuremath{\sigma}-additivity and absolute-continuity criterion for P-ideals: no maximal Rudin--Blass quotient; arbitrary algebra universal obstruction; corresponding signed WC1 P-filter iff. \emph{Status:} Complete ZFC proofs independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/measure-theory/random-subsequence-exhaustion-ideal-criterion.md}{51. Balcerzak--G\l{}\k{a}b--Wachowicz (2016), final open problem}}\\
Exact deterministic finite submeasure tests for analytic P-ideals preserving almost-sure ideal convergence under Bernoulli subsequences; sharp half-scale mass criterion for monotone summable ideals; analytic P fixed point without property (G). \emph{Status:} ZFC proof independently checked twice; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/measure-theory/lipecki-c0-vector-measure-representation-aleph-omega.md}{62. Lipecki (2014); Rodr\'{i}guez Problem 4.5 (2016/2017); 2024/2025 positive finite-aleph theorem}}\\
ZFC negative at the least possible density $\aleph_\omega$ for canonical \ensuremath{c_{0}}(\ensuremath{\Gamma})-valued \ensuremath{L^{1}} representation; even Banach-lattice isomorphism on another measure algebra is impossible. \emph{Status:} Complete proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/uhf-unital-embedding-prime-cardinal-multiplicities.md}{84. Farah (2009/2010); Farah--Katsura, Problems 7.1--7.2 (2013/2015), p.122}}\\
Complete ZFC classification of unital embeddings by pointwise prime cardinal multiplicities; in particular uncountable tensor powers of \ensuremath{M_{2}} cannot embed unitally into CAR tensored with uncountably many \ensuremath{M_{3}} factors. \emph{Status:} Proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/banach-spaces/l1-property-d-infinity-tilted-martingale-counterexample.md}{89. Dilworth--Girardi Q3.9 (1996/2001), Rodr\'{i}guez P5.8 (2016)}}\\
\ensuremath{L^{1}}[0,1] fails ($D_\infty$), even finite-valued norm-one-bounded functions: every fixed scalar evaluation tends to zero in measure, but every thinning has one indicator witness with a.s. limsup >3/8. \emph{Status:} Proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-nonch-exact-uniform-matrix-range-model.md}{97. FKV \S{}5.3 intermediate norm-diagram problem}}\\
A non-CH model where every final exact unital C*-algebra of density\ensuremath{\leq}c has ordinary norm and uniformly all-matrix-level quadratic-range convergence in fixed \ensuremath{O_{2}}; exact prefix rows allow at most countably many eventual common alignments. \emph{Status:} Complete stated theorem and obstruction; independent AI review; not universality of the standard Calkin algebra.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-nonsplit-root-arbitrary-cone-tensor-packet-forcing.md}{106. FKV \S{}5.3, extension of a prescribed embedding}}\\
A continuum-preserving \ensuremath{\sigma}-centered forcing extends any prescribed Calkin embedding by continuum-many arbitrary cone-unitized tensor factors of density\ensuremath{\leq}c, without exactness or separability; a nonzero Fredholm index of an image unitary can prevent extension by an ordinary $O_2$ tensor factor. \emph{Status:} The stated theorem is proved; independent AI review; no assertion for arbitrary ordinary tensor factors or for universality in the final model.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/algebra/group-theory/protasov-slobodianiuk-2014-free-group-four-large-partition.md}{108. Protasov--Slobodianiuk Q5.3 / published Q4 (2014), survey Q10.2 (2015)}}\\
ZFC positive answer: every free group on at least two generators partitions into countably many cells, each covered on both sides by three translates, improving the previously asked 5-large bound by signed cancellation markers. \emph{Status:} Complete proof; independent AI review; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/b61e1f85d268aafdfe002603a99407d58afc538f/functional-analysis/operator-algebras/calkin-arbitrary-hilbert-module-gram-packet-relative-embedding.md}{119. FKV \S{}5.3 companion, arbitrary relative modules}}\\
Arbitrary prescribed faithful base embedding extends to faithful linking algebra of a ground Hilbert module via \ensuremath{\sigma}-linked forcing (\ensuremath{\sigma}-centered in semisplit case). \emph{Status:} Complete relative theorem; independent AI review; no multiplier extension or global claim.
\end{itemize}
\subsection{Independent research archive (75 entries)}
\begin{itemize}[leftmargin=0pt,label={},itemsep=0.8em]
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/operator-algebras/sakai-af-scale-shift.md}{1. Sakai--Elliott / Corona Rigidity Q4.19 (1974; 2025)}}\\
Countably many nonisomorphic simple AF algebras with identical simple corona. \emph{Status:} Complete ZFC proof; Hexagon preprint 2701.01959v1; no historical priority claim; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/operator-algebras/hadwin-maximal-projection-nests.md}{2. Hadwin 1998 maximal projection chain conjecture}}\\
Cohen c=\ensuremath{\omega_{2}} model of all maximal nests order-isomorphic; diagonal and masa realizations. \emph{Status:} Complete consistency proof; priority provisional; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/operator-algebras/farah-2023-conj61-stable-calkin-corona.md}{3. Farah 2023 Conjecture 6.1, stable case}}\\
No noncompact \ensuremath{\sigma}-unital stable C*-algebra has standard Calkin corona. \emph{Status:} Complete stable case only; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/operator-algebras/farah-2023-conj61-quasitraceable-calkin-corona.md}{4. Farah 2023 Conjecture 6.1, quasitrace/regular case}}\\
Uncountable \ensuremath{K_{0}} for quasitraceable continuous-scale coronas. \emph{Status:} Partial general conjecture; complete stated branches; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/operator-algebras/eagle-vignati-farah-zero-dimensional-saturation.md}{5. Eagle--Vignati 2015 Thm 5.13 and Farah--Vignati 2022 Q6.4}}\\
Exact two-layer saturation classification for zero-dimensional abelian C*-algebras. \emph{Status:} Complete ZFC proof; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/operator-algebras/farah-hirshberg-vignati-q65-cuntz-nonuniversality.md}{6. Farah--Hirshberg--Vignati 2017 Q6.5}}\\
Uncountable UHF and uncountable compact cube C*-algebras do not embed into generalized Cuntz projection corners. \emph{Status:} Complete ZFC negative answer; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/operator-algebras/vaccaro-finite-commuting-lifting-obstructions.md}{13. Vaccaro 2016/2019 Q4.1}}\\
Finite commuting-lift obstructions in every size covered by the theorem; all odd sizes \ensuremath{\geq}3 newly constructed. \emph{Status:} Complete finite-size results; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/operator-algebras/farah-szabo-remark46-unprojected-corona-sequence-map.md}{14. Farah--Szab\'{o} 2025 Remark 4.6}}\\
Full unprojected corona expectation multiplicativity. \emph{Status:} Complete stated theorem; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/operator-algebras/koszmider-compact-masa-classification-ch.md}{17. Koszmider 2026 Thm 1.1(B) extension question}}\\
Under CH, exact classification of Gelfand spaces of all standard Calkin masas. \emph{Status:} Complete stated theorem; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/banach-spaces/sq-omega-erdos-upper.md}{23. Banach--Mazur separable quotient problem}}\\
\ensuremath{\omega}-Erd\H{o}s consistency upper bound via product random forcing. \emph{Status:} Complete upper bound; exact strength open; independent AI review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/dynamical-systems/donoso-shao-entire-rigidity-sequences.md}{36. Donoso--Shao, Problem 1.3 (2015/2017)}}\\
Exact uniform rigidity sequence criterion; every nonperiodic ergodic measurable rigidity sequence has entire-sequence topologically weak mixing uniformly rigid realization. \emph{Status:} Complete proof independently checked twice; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/dynamical-systems/flw-general-polynomial-power-recurrence.md}{40. Frantzikinakis--Lesigne--Wierdl, Question 3 (2007/2009)}}\\
For any finite nondegenerate integer polynomial pattern with zero constant terms, an infinite set realizes an arbitrary prescribed spectrum of good and bad powers. \emph{Status:} ZFC proof independently checked twice; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/dynamical-systems/griesmer-higher-bohr-hamming-recurrence.md}{42. Frantzikinakis--Lesigne--Wierdl (2006), remark after Proposition 2.2; Frantzikinakis Problem 5 (2016); Griesmer Conjecture 16.1 (2023/2024)}}\\
Uniform higher Bohr--Hamming root recurrence; for every fixed k\ensuremath{\geq}2 a set recurrent for all fixed-length linear patterns whose k-th powers are not measurably recurrent (the arithmetic-progression k=2 case was known). \emph{Status:} ZFC proof independently checked twice; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/dynamical-systems/irrational-rotation-rigidity-analytic-complete.md}{48. Badea--Grivaux--Matheron, Question 6.5 (2018/2019; published 2021)}}\\
The sequences admitting irrational rotation rigidity form a $\Sigma^1_1$-complete, non-Borel class even among strictly increasing positive integer sequences; uncountable convergence subgroups also $\Sigma^1_1$-complete. \emph{Status:} Earlier stronger result: Wang, Hexagon 2612.10250v1 (Dec. 28, 2026); alternate proof only; not a new open-problem resolution.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/banach-spaces/rearrangements-haar-null-compact-catcher.md}{52. Balcerzak, 2018 lecture slides, final open question on Haar nullness}}\\
Each achievable ordinary fixed-sum rearrangement fibre is a left compact-catcher in $S_\infty$; universal Haar-null conjecture false even for Fin. \emph{Status:} ZFC proof independently checked twice; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/measure-theory/random-signed-subseries-ideal-convergence.md}{53. Balcerzak--Pop\l{}awski--Wachowicz, Q4.6 and \S{}5 (2018/2019)}}\\
For analytic/coanalytic ideals, almost-sure signed ideal convergence equals ordinary signed convergence; exact Bernoulli subseries criterion and PLI iff a divergent deterministic series admits almost-sure ideal-convergent subseries; wPLI insufficient. \emph{Status:} ZFC proofs independently checked twice; public preprint scope, final journal body not checked, priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/banach-spaces/weak-lebesgue-three-space-null-packet-transfer.md}{55. Mart\'{i}nez-Cervantes (2015/2016), open question before Th. 2.17; 2017 thesis}}\\
WLP is a three-space property in ZFC, without reflexivity or density restrictions, by transferring null-set estimates through a Cantor-space construction. \emph{Status:} Complete proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/banach-spaces/riemann-limit-sums-c0-nonconvex.md}{58. Kadets--Kadets (1997); Rodr\'{i}guez Problem 3.3 (2016/2017); explicitly open Slobodianiuk (2023)}}\\
Bounded Borel \ensuremath{c_{0}}-valued function with exact nonconvex V limit set; realizes every nonempty bounded closed star-shaped subset of \ensuremath{c_{0}} up to linear isometry, and every compact one literally in spaces containing \ensuremath{c_{0}}. \emph{Status:} ZFC proofs independently checked twice; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/dynamical-systems/induced-measure-chaos-over-distal-homeomorphism.md}{59. Shao--Zhu--Chen, Remark 5.7(2), 2019 arXiv stem / 2020 online / 2022 journal}}\\
Minimal distal homeomorphism without Li--Yorke pairs whose induced probability-measure system has a continuum scrambled segment; stronger separate DC2 example. \emph{Status:} ZFC proofs independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/operator-algebras/positive-projection-principal-ideal-f-algebra.md}{61. Wickstead, Problem 16 (2014 workshop/2017)}}\\
Exact ambient principal-ideal criterion for positive projection P, and in Dedekind complete E iff P is a band projection; negative nonunital faithful isometric example. \emph{Status:} ZFC proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/dynamical-systems/frequent-hypercyclic-irregular-all-bounded-open-returns.md}{64. Grivaux Questions 3.1--3.3 (2017/2018), Q3.2 reiterated by Gilmore (2020)}}\\
One frequent hypercyclic vector for 2B on \ensuremath{\ell^{2}} whose every bounded open return set lacks natural density and any positive-natural-density subset; exact lower/upper densities for every ball; every FHC vector for every FHC operator is irregular on some bounded open subset; all Th. 1.2 operators admit simultaneous all-bounded-open irregularity. \emph{Status:} ZFC proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/leftmost-hammersley-stationary-law-and-nonmarkov.md}{65. Aldous--Diaconis 1993 notes (spatial Markov conjectural remark); Aldous 2018 posted stationary-law question}}\\
Explicit all-k stationary joint density via hook/skew tableaux and controlled truncation; spatial index process is not Markov. \emph{Status:} ZFC proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/cayley-metropolis-geometric-resolvent-degree-bound.md}{66. Aldous, Metropolis on Cayley graphs, remaining third question (2009); Ferudun 2026 answered first two}}\\
Explicit decreasing relaxation bound $(d+1-p)/(1-\sqrt{1-p})^2$ for every finite connected simple regular graph, asymptotically sharp as p\ensuremath{\to}1; earlier Cayley limit and negative clauses credited. \emph{Status:} Proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/measure-theory/scalarly-measurable-closed-convex-no-individual-selector.md}{68. Rodr\'{i}guez, Problem 2.7 (2016/2017)}}\\
ZFC bounded closed convex multifunction in \ensuremath{\ell_{1}}(\ensuremath{\omega_{1}}) with no scalar-measurable selector, distinct from universal-selector question. \emph{Status:} Proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/dynamical-systems/trivial-distal-factor-nowhere-dense-scrambled-sets.md}{69. Blanchard--Huang--Snoha (2008), p.323}}\\
Totally transitive homeomorphism with a Cantor scrambled set, all scrambled sets nowhere dense, trivial maximal distal factor; Cantor-space companion. \emph{Status:} ZFC proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/logic/computable-analysis/banach-distinguishing-coloring-separated-markers.md}{70. Bazhenov--Greenberg--Melnikov--Miller--Ng, \S{}2.2 (2020/2021)}}\\
Every real separable Banach space has a distinguishing two-coloring, computable in every computable Banach presentation without a Schauder basis. \emph{Status:} ZFC and effective proofs independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/banach-algebras/pseudo-amenability-dense-homomorphism-counterexample.md}{71. Zhang, Question 8 (2010), p.449}}\\
Boundedly pseudo-contractible source maps contractively and injectively onto a dense subalgebra of a commutative semisimple reflexive Banach algebra with no approximate identity; only pseudo-amenability/contractibility clauses. \emph{Status:} ZFC proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/logic/algorithmic-randomness/pointwise-marstrand-line-randomness.md}{72. Neil Lutz, \S{}5 (2017), ACM SIGACT News 48(4)}}\\
dim(a,b)>1 and x ML-random relative to (a,b) imply planar (x,ax+b) ML-random; sharp threshold 1 using credited 2015 theorem; fully relativized. \emph{Status:} Two proofs independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/harmonic-analysis/local-fatou-zygmund-interpolation-cofinite.md}{73. Graham--Hare--Ramsey (2009), p.177; Graham--Hare (2013), Problem P10}}\\
For every compact abelian group, arbitrary open U and \ensuremath{RI_{0}}(U) set E, a single cofinite subset is \ensuremath{FZI_{0}}(U), no enlargement or finite partition; local coefficients controlled by an abelian collision estimate. \emph{Status:} ZFC proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/nearest-record-means-integrable-pointwise-convergence.md}{74. Fremlin, \S{}8E (2010), p.29; Mycielski bounded-case predecessor}}\\
For every integrable function on [0,1], strict nearest-record averages converge to the function a.e. for almost every i.i.d. uniform trajectory, even in average absolute deviation; extends to every atomless Euclidean Radon probability, including ties. \emph{Status:} ZFC proofs independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/anisotropic-random-walk-exact-recurrence.md}{75. Cs\'{a}ki--F\"{o}ldes--R\'{e}v\'{e}sz Conjecture 1.1 (2015); Cs\'{a}ki--F\"{o}ldes Question 1 (2024); Stenlund (2012/2013), A4 conjecture, repeated 2024 Remark 5}}\\
Exact recurrence criterion $\sum_{n\ge1}(n\sum_{|j|\le n}p_j^{-1})^{-1/2}=\infty$ with no uniform ellipticity or regularity; explicit logarithmic counterexample to 2015 conjecture; aperiodicity iff A4 for arbitrary balanced environments. \emph{Status:} Proofs independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/harmonic-analysis/bounded-length-i0-nonsymmetric-union-integers.md}{76. Graham--Hare, Definition 5.2.5 and Remarks 5.2.8(ii), P9 (2013), pp.79--80}}\\
Both questions: E\ensuremath{\subset}\ensuremath{\mathbb Z} with bounded local interpolation length yet E\ensuremath{\cup}(\ensuremath{-}E) not \ensuremath{I_{0}}; compact binary product separates bounded local constants from bounded length, even positive Hermitian constants; same integer example also refutes the P11 sum-side zdhd implication. \emph{Status:} ZFC proofs independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/logic/algorithmic-randomness/pointwise-katz-tao-furstenberg-inequality.md}{77. Neil Lutz, \S{}3 (2017), pointwise Katz--Tao question}}\\
General pointwise Ren--Wang inequality
$\dim(x,ax+b)\geq \min\{\alpha+\beta,(3\alpha+\beta)/2,\alpha+1\}$
for $\alpha=\dim^{a,b}(x)>0$, $\beta=\dim(a,b)>0$; original bound $\geq 5/4$, hence uniform positive gap. \emph{Status:} Proof independently checked; classical Ren--Wang theorem credited; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/mycielski-regularity-compact-homogeneous-measures.md}{78. Fremlin, Questions 8A--8C (2010), p.29}}\\
Every invariant probability on a compact metric space with transitive isometries is Mycielski-regular, including his counterexample to moderated tessellations; every Euclidean Radon probability also regular, including atoms and arbitrary measurable nearest ties. \emph{Status:} ZFC proofs independently checked; priority under review, especially classical Euclidean 8A.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/lebesgue-density-not-mycielski-regularity-multiscale-hubs.md}{79. Fremlin, Question 8D (2010), p.29}}\\
Compact atomless full-support probability with Lebesgue density property but not Mycielski-regular; binary nearest-neighbor error limsup\ensuremath{\geq}1/2 almost surely. \emph{Status:} ZFC proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/brownian-span-invariance-and-interior.md}{80. Evans--Pitman--Tang, Conjectures 3.12--3.13, Problem 3.8(1) (2015/2017); partial 3.6(1), 3.11}}\\
Discrete spans converge in Hausdorff law, a.s. under Knight coupling; Brownian span equals closure of interior, null boundary, first missing lag diffuse; normalized count converges to half its Lebesgue measure. \emph{Status:} ZFC probability proofs independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/wiener-hausdorff-dimension-holder-paths.md}{81. Bailleul, \S{}1.1 (2011)}}\\
Exact Wiener--Hausdorff dimension max(0,2\ensuremath{-}2\ensuremath{\alpha}) of \ensuremath{\alpha}-H\"{o}lder paths for \ensuremath{\alpha}\ensuremath{\geq}1/2, both literal dyadic increment partitions and their cumulative nested refinement. \emph{Status:} Proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/empire-percolation-rate-nonmonotonicity.md}{82. Aldous--Ong--Zhou, suspected failure of implication (4) (2009/2010)}}\\
Strictly positive rigid-motion-invariant merger rates \ensuremath{\lambda_{1}}\ensuremath{\leq}\ensuremath{\lambda_{2}} on one common stationary mixed-square tessellation; \ensuremath{\lambda_{1}} hegemonic and \ensuremath{\lambda_{2}} non-hegemonic. Does not address constant-rate \ensuremath{\lambda}=1. \emph{Status:} Proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/markov-surprise-bounded-degree-and-large-time.md}{83. Norris--Peres--Zhai (2014/2017), conjectured square-root-log estimate; Chiclana (2026), Remark 7.2 remaining bounded-degree question}}\\
All-time $P_x(\tau_y=t)\leq C\sqrt{D(1+\log n)}/t$ on degree-D graphs; general reversible large-time bound $C\sqrt{\max(1,\log(1/\pi(x)))}/t$ for t\ensuremath{\geq}4n+4; unrestricted refutations credited to Chiclana. \emph{Status:} Proofs independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/uniform-markov-clt-rare-slow-mode-counterexample.md}{87. Aldous--Fill, Open Problem 4.30 (chapter 1994; book 2002/2014)}}\\
No uniform chain-independent Gaussian approximation depending only on observable sup norm and normalized time, even finite uniform reversible chains and \ensuremath{\pm}1 observables; rare slow and fast refresh modes. \emph{Status:} Proof independently checked; Lezaud corrected bound credited; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/sinclair-flow-congestion-metric-median-diameter.md}{88. Aldous--Fill / Sinclair, Open Problem 4.49 (chapter 1994)}}\\
Elementary metric-median proof of known $O(\tau_2\log n)$ congestion bound; diameter cannot replace log n even at diameter one and bounded relaxation time. \emph{Status:} Proof independently checked; Leighton--Rao bound credited; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/logic/descriptive-set-theory/miller-q23-rectangle-hierarchy-level-two-proper.md}{90. Miller, On the Length of Borel Hierarchies, Q23 (2016)}}\\
Positive consistency answer: under b=c the generated rectangle \ensuremath{\sigma}-algebra collapses at level two; in Laver's model it is nevertheless proper even with $c=2^{\omega_1}=\omega_2$. \emph{Status:} Proof independently checked; priority under review.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/operator-algebras/calkin-tailored-sigma-centered-split-relative-extension.md}{91. FKV \S{}5.3 (2018/2019), extension of a prescribed embedding; Vaccaro (2018)}}\\
A source-specific \ensuremath{\sigma}-centered forcing extends any prescribed split embedding along an inclusion into a faithfully separably representable C*-algebra, including arbitrary cross-relations; for a fixed amplified split embedding, extensions by continuum many Cuntz isometries and by varying minimal tensor factors, plus full star amalgams of faithfully separably representable factors along varying separable attachments; not general universality. \emph{Status:} Independent mathematical check; concrete implementation of nonseparable Voiculescu, priority not claimed.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/operator-algebras/calkin-marked-norm-diagram-unitary-alignment.md}{96. FKV \S{}5.3 unitary alignment of norm data (not full problem)}}\\
Uniform quadratic matrix-range distance gives an explicit unitary alignment bound; ordinary norm convergence suffices for locally UCP-liftable exact limits, including nuclear limits and nonexact rows; MF free group obstruction and no fixed separable C*-algebra realizing all the specified uniform matrix-range types. \emph{Status:} Proof of the stated result; independent AI review; no novel matrix-range metric or universality claim.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/operator-algebras/calkin-phantom-index-split-limit-obstruction.md}{98. FKV \S{}5.3 (2018/2019), partial split schemes}}\\
Coherent split finite-dimensional embeddings of CAR\ensuremath{\oplus}\ensuremath{\mathbb C} into Q lack a split limit, via 2-adic index residues; rules out literal countable closure, not all strategic forcing. \emph{Status:} Independent AI review; direct classical phantom-extension obstruction, no priority claim.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/banach-spaces/sq-no-countable-sequences-dual-quotient-absoluteness.md}{100. Banach--Mazur separable quotient problem, forcing repair}}\\
No-new-countable-sequence extensions cannot create a separable dual or reflexive quotient of a fixed ground Banach space of any density; additional target classes by bidual density and dual subspaces; unrestricted SQ and weak-star intersection properties absolute for fixed Asplund spaces. \emph{Status:} The stated theorem is proved; independent AI review; exact consistency strength unresolved.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/banach-spaces/sq-dual-strictly-singular-extension-transfer.md}{102. Banach--Mazur separable quotient problem, quotient extension theorem}}\\
If the dual restriction in an exact Banach sequence is strictly singular, SQ of the middle space implies SQ of its quotient; quantitative compact correction and evaluation criterion. \emph{Status:} The stated theorem is proved; independent AI review; no new non-Asplund noSQ example or consistency lower.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/operator-algebras/calkin-countably-generated-continuous-fields-metrizable-descent.md}{105. FKV \S{}5.3, embeddings of particular classes}}\\
Metrizable descent gives ZFC C(X)-linear \ensuremath{O_{2}} subtrivialization for exact fields or nuclear fibers generated by countably many central sections. In Boolean-universal models every such field with MF fibers and base weight\ensuremath{\leq}c embeds in a finite-matrix Fr\'{e}chet quotient and the standard Calkin algebra, using joint scalar/fiber norm control. \emph{Status:} The stated theorems are proved; independent AI review; not global universality or a historical priority claim.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/ordered-banach-algebras/wickstead-2017-p12-universal-dedekind-complete-extension.md}{107. Wickstead Problem 12 (2014 workshop; Positivity 2017)}}\\
Negative answer already for C([0,1],R): the uniqueness of extensions of point-evaluation homomorphisms, applied to ultrafilter limits and ordinary evaluations, forces a positive retraction from any proposed universal complete extension, which would make C([0,1]) Dedekind complete. Exact C(K) characterization. \emph{Status:} Complete proof; independent AI review; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/banach-spaces/aviles-rodriguez-2016-p218-property-k-interval-incidence.md}{109. Avil\'{e}s--Rodr\'{i}guez Problem 2.18 (2016)}}\\
Explicit separable WSC Banach lattice with normalized unconditional basis and no \ensuremath{c_{0}} fails property (K); finite interval-incidence norm and weakly null \ensuremath{\ell_{2}} coordinate witnesses. Broader WSC-only Problem 1.9 already answered in 2026. \emph{Status:} Complete proof; independent AI review; priority provisional for stronger P2.18.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/geometry/finucane-2011-q7-voronoi-maximal-infinite-cells.md}{111. Finucane Question 7 (2011 preprint; 2013 journal)}}\\
For infinite connected vertex-transitive graphs, the number of infinite Voronoi cells is unbounded over finite site sets if and only if growth is nonlinear; in the locally finite case, a uniform bound $N$ implies the ball bound $N^2(2R+1)$. \emph{Status:} Complete proof; independent AI review; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/zerner-2011-op5a-continuous-monotone-interpolation.md}{112. Zerner Open Problem 5(a) (2010 preprint; EJP 2011)}}\\
Exact local truncated forward-distance summability criterion under independence and first-order stationarity; PPP reciprocal-intensity corollary. \emph{Status:} Complete proof under source's IND + 1STAT assumptions; independent AI review; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/operator-algebras/calkin-small-algebra-global-semisplit-embedding-forcing.md}{115. FKV \S{}5.3 companion, semisplit subclass}}\\
A source of density \ensuremath{\leq}c has a globally UCP-liftable faithful Calkin embedding in a cardinal- and continuum-preserving ccc extension iff all ground matrix state spaces are ccc. \emph{Status:} The asserted equivalence is proved; independent AI review; not unrestricted universality.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/angel-2015-independent-stationary-matchings-one-double-ray.md}{117. Angel Question 4 (Warwick 2015)}}\\
Independent stationary perfect matchings of \ensuremath{\mathbb Z} with a single spanning double ray; sharp obstruction if both have finite cut crossings. \emph{Status:} Complete proof; independent AI review; not the stronger 2019 total-ergodicity conjecture; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/holroyd-2009-q5-periodic-primitive-ray-blockers.md}{118. Holroyd Question 5 (2009 preprint; 2011 journal)}}\\
There exist two disjoint jointly stationary ergodic planar point processes of unit intensity that almost surely admit no planar perfect matching, even a nonstationary one, using the closed-segment definition. \emph{Status:} Complete proof; independent AI review; not a general-position or Poisson result; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/benjamini-paquette-pfeffer-2014-anchored-expansion-heat-kernel-counterexample.md}{120. Benjamini--Paquette--Pfeffer heat-kernel question after Conjecture 1.10 (2014 preprint; 2018 journal)}}\\
Reversible positive anchored expansion, exponential growth, all finite degree moments, yet subsequential quenched return \ensuremath{\geq}$\exp(-C(\log n)^2)$. \emph{Status:} Complete proof; independent AI review; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/aldous-2018-polish-strong-feller-pseudofinite-excessive-energy.md}{121. Aldous 2018 Polish-Feller realization question}}\\
Type-measure realization with positive-time strong Feller and stochastic continuity via integrable excessive energy; no local compactness or fixed suggested metric claim. \emph{Status:} Proof of the stated result; independent AI review; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/white-2013-random-basic-walk-complete-graph-cycle-law.md}{122. White 2013 thesis Conjecture 5.3; 2014 JMM lecture}}\\
Exact phase-dependent limiting survival law, expected cycle-entry time 1.80755359\ldots{}n, all moment convergence. \emph{Status:} Complete proof; independent AI review; thesis conjecture, priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/rahman-2015-percolation-tree-entropy-strict-monotonicity.md}{123. Rahman open question (MIT course notes 2015, p.100)}}\\
Strict increase in p on supercritical interval; recursive scalar resistance formula via finite-hair removal. \emph{Status:} Complete proof; independent AI review; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/orenshtein-shinkar-2011-greedy-random-walk-parity-overhead.md}{124. Orenshtein--Shinkar Remark 2.3, Conjecture 4.2 and Q1 (2011 preprint; 2014 journal)}}\\
Odd n $\Theta(n)$ overhead, even n $\Theta(n\log n)$, resolving intended even-degree case and correcting unrestricted wording. \emph{Status:} Complete proof; independent AI review; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/geometry/evans-lanoue-2015-q103-subtree-length-expectation-split-spectrum.md}{125. Evans--Lanoue Q7.3 (2015 preprint), Q10.3 (2018 journal)}}\\
Exact split-size length invariant, binomial inversion, full weighted and combinatorial realization ranges. \emph{Status:} Proof of the stated result; independent AI review; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/algebra/lenz-schwarzenberger-veselic-2011-symmetric-grid-folner-monotile-counterexample.md}{126. Lenz--Schwarzenberger--Veseli\'{c} \S{}6 conjecture (2011 corrected preprint)}}\\
Integer monotiles in a nested exhausting tempered F\o{}lner sequence have no inversion-symmetric grid even after translating. \emph{Status:} Proof of the stated result; independent AI review; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/liggett-steif-2005-q4-q3-contact-process-bounded-degree-domination.md}{127. Liggett--Steif Q4 and Q3 (2005 preprint; 2006 journal)}}\\
Uniform large-infection Bernoulli domination on every infinite connected bounded-degree graph, implying percolation when site threshold <1. \emph{Status:} Proof of the stated result; independent AI review; Q5 not answered; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/operator-algebras/calkin-finite-clifford-abstract-unitary-calibration.md}{128. FKV \S{}5.3 equivalent formulation}}\\
A single fixed finite scalar group calibrates abstract unitary group homomorphisms into Q, recovering faithful C*-embeddings without assuming continuity. \emph{Status:} Complete exact reduction; independent AI review; not a consistency solution.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/angel-balka-peres-2014-q52-vanishing-high-dimensional-lis-exponent.md}{129. Angel--Balka--Peres Q5.2 upper subquestion (2014 preprint; 2017 journal)}}\\
For fixed d, random-walk coordinatewise LIS at most $n^{C_d+o(1)}$ whp, $C_d=O(d^{-1/2})\to0$. \emph{Status:} Proof of the stated result; independent AI review; not optimal exponent; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/aldous-1993-2018-drift-jump-hammersley-stationary-determinant.md}{130. Aldous 2018 research question, 1993 notes antecedent}}\\
Explicit arbitrary-threshold joint survival determinant with nonnegative terms and Poisson truncation bound. \emph{Status:} Complete formula; independent AI review; known earlier Gamma mixture credited; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/bordenave-lacoin-2018-anisotropic-ramanujan-a-finite-dart-surgery.md}{131. Bordenave--Lacoin Question (A) (2018 preprint; 2022 journal)}}\\
Connected finite Schreier sequence is asymptotically Ramanujan for uniform p but not strictly positive symmetric q. \emph{Status:} Proof of the stated result; independent AI review; not arbitrary prescribed pair (B); priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/analysis/kiselev-2016-p6-multidimensional-clm-odd-kernel-two-lobe-blowup.md}{132. Kiselev Problem 6 (2016 conference; 2017 preprint)}}\\
Two separated signed lobes force finite-time $L^\infty$ blowup for every nonzero real smooth odd homogeneous convolution CZ kernel, including 2D Riesz transforms. \emph{Status:} Alternative restricted proof; original Kiselev question previously resolved by Bianchini--Elgindi (2025), Section 2.1.3; not a new open-question resolution.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/benjamini-kozma-lovasz-romik-tardos-2003-tree-return-hidden-spectrum-linear-classification.md}{133. Benjamini--Kozma--Lov\'{a}sz--Romik--Tardos \S{}5 (2003 preprint; 2006 journal)}}\\
Equal-size return-identical rooted trees have distinct hidden eigenvalues; complete linear-fractional h classification. \emph{Status:} Both stated answers are proved; independent AI review; no quadratic classification; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/erdos-revesz-shi-toth-2000-favourite-duration-normalized-oscillation.md}{134. Erd\H{o}s--R\'{e}v\'{e}sz list, Shi--T\'{o}th \S{}3.7 (2000 survey)}}\\
Almost surely exponent one, normalized liminf 0 and limsup 1, cluster set [0,1] under literal all-ties convention. \emph{Status:} Proof of the stated result; independent AI review; no finer distribution; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/benjamini-izkovsky-kesten-2006-bridge-range-op3-spectral-upper-law.md}{135. Benjamini--Izkovsky--Kesten OP3 (2006 preprint; 2007 journal)}}\\
Unrestricted transitive upper-tail law with spectral refinement, no assumed limit; necessary direction of OP1. \emph{Status:} Proof of the stated result; independent AI review; source deletion identities credited; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/geometry/benjamini-2013-q56-local-ball-minimum-diameter-quadratic.md}{136. Benjamini Q5.6 (2012 workshop; 2013 chapter), 2024 notes OP2.5}}\\
Fixed degree 39, uncolored radius-r local model forces minimum diameter $\Theta(r^2)$ among arbitrary connected competitors. \emph{Status:} Proof of the stated result; independent AI review; not optimal general upper bound; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/operator-algebras/calkin-finite-calibrated-projection-hypergraph-compactness.md}{137. FKV \S{}5.3 equivalent formulation}}\\
A fixed finite set of scalar matrices in $M_{96}$ suffices: Calkin universality iff finite-solvable projection orthogonality/partition diagrams of size \ensuremath{\leq}c have solutions in the standard Calkin algebra. \emph{Status:} Complete exact reduction; independent AI review; not a non-CH model.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/probability/benjamini-izkovsky-kesten-2006-op4-lamplighter-bridge-superdiffusive.md}{138. Benjamini--Izkovsky--Kesten OP4 related diffusive-bridge conjecture (2006 preprint; 2007 journal)}}\\
Symmetric finite-lamp lamplighter over $\mathbb Z^d$: midpoint and maximum scale $n^{d/(d+2)}$ with exponentially high bridge probability. \emph{Status:} Proof of the stated counterexample; independent AI review; not first stochastic comparison clause; priority provisional.
\item \textbf{\href{https://github.com/EgoFakeFantasy/ApplicationsOfMADTheory/blob/0a78a7a59dbd0ab16a9f0a48e298c579bc1fc774/functional-analysis/operator-algebras/calkin-uncalibrated-projection-hypergraph-compactness.md}{139. FKV \S{}5.3 pure positive equivalent formulation}}\\
Finite magic-square gadgets eliminate all named scalar constants; universality iff \ensuremath{\leq}c finite-solvable orthogonality and partition-of-1 projection diagrams are realizable in the standard Calkin algebra. \emph{Status:} Complete exact reduction; independent AI review; existing hypergraph framework credited; no non-CH model.
\end{itemize}

\end{document}